\documentclass[letterpaper,11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Dolgopyat's Problem 14: Fermi acceleration in typical noncircular periodic elliptic billiards}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\renewcommand{\paragraph}[1]{\subsubsection*{\textbf{#1}}}
\numberwithin{equation}{section}
\title[Fermi acceleration in moving ellipses]{Dolgopyat's Problem 14: Fermi acceleration in typical noncircular periodic elliptic billiards}
\date{December 29, 2026}
\makeatletter
\@ifclassloaded{amsart}{%
  \author{Ian D'Ambrosio}
  \let\nth@setauthors\@setauthors
  \def\@setauthors{\nth@setauthors
    {\par\nobreak\smallskip\centering\normalfont\small Nth Research Collective\par}}
}{%
  \author{Ian D'Ambrosio\\ Nth Research Collective}
}
\AtBeginDocument{\@ifpackageloaded{hyperref}{\hypersetup{pdfauthor={Ian D'Ambrosio}}}{}}
\makeatother
\begin{document}
\begin{abstract}
A smooth periodic ellipse with distinct semiaxes admits an accelerating orbit if its eccentricity has a nondegenerate critical point.
The speed grows at least as fast as a positive multiple of $t^{1/3}$, even when the axes do not rotate.
This answers Problem 14 in the extended version of Dolgopyat's 2006 lecture for an open dense set of noncircular motions.
Suppose the motion is analytic, the center is fixed and the ellipse never becomes a circle.
Then every orbit has bounded speed exactly when both semiaxes and the angular velocity are constant.
The key step is to retain the individual impact times during an excursion away from the major axis.
They distinguish the two sides of a turning point even when the instantaneous rate of change of eccentricity vanishes.
\end{abstract}
\maketitle

\section{When does an ellipse accelerate a particle?}

At laboratory time $t$ the wall consists of the points
\begin{equation}\label{wall}
 x=c(t)+a(t)R_{\phi(t)}(\cos\theta,b(t)\sin\theta),
 \qquad a>0,\quad 0<b<1.
\end{equation}
Here $R_\phi$ denotes rotation through $\phi$. The center $c$, the functions $a,b$ and the angle $\phi$ modulo $\pi$ are smooth with common period $T$.
We can double the period to orient the axes. The semiaxes are $a$ and $ab$. Write $e=\sqrt{1-b^2}$ for the eccentricity.
A dot denotes a derivative in laboratory time.

The particle moves freely inside the wall. At a collision let $n$ be the outward unit normal and $w$ the velocity of the wall point.
The incoming and outgoing velocities satisfy
\[
 v^+=v^- -2\big((v^--w)\cdot n\big)n.
\]
Only the normal component of $w$ matters. A regular future orbit has transverse collisions and no finite accumulation of collisions.
Every speed estimate includes both velocities at a collision.

\begin{theorem}[A turn of the eccentricity]\label{turn}
Suppose $\dot e(t_*)=0$ and $\ddot e(t_*)\ne0$. For every $V>0$ there is a regular future orbit with initial speed greater than $V$ and
\[
 |v(t)|\ge C t^{1/3}\qquad(t\ge t_0).
\]
If $\dot\phi(t_*)\ne0$, one can instead require
\[
 |v(t)|\ge \exp(C\sqrt t)\qquad(t\ge t_0).
\]
The constants $C>0$ and $t_0$ can depend on the orbit.
\end{theorem}

\begin{theorem}[Fixed center]\label{analytic}
Suppose the motion is real analytic and $c$ is constant.
Every orbit has bounded speed if and only if $a,ab$ and $\dot\phi$ are constant.
In every other case some regular future orbit satisfies
\[
 |v(t)|\ge C t^\gamma\qquad(t\ge t_0)
\]
for some $C,\gamma>0$ and finite $t_0$.
\end{theorem}

The bound in the rigid case is individual and holds wherever the trajectory is defined.
It requires no assertion about continuation at a singularity.
Neither theorem covers an ellipse that becomes a circle even once.

For example, take $c=0$, $a=1$ and $e(t)=(6+\cos t)/10$.
The eccentricity lies between $1/2$ and $7/10$, with $\ddot e(0)=-1/10$.
Theorem~\ref{turn} gives the cubic root bound for $\phi=0$ and the exponential in $\sqrt t$ for $\phi=t$.
Replace $e$ by $3/5$ and both motions have only bounded speeds.
But if we now set $a(t)=2+\cos t$, Theorem~\ref{analytic} gives escape in both cases, with no change in eccentricity.

\subsection{Which motions are typical?}
Dolgopyat asks in \cite[Problem 14, p.~19]{Dol}:
\begin{quote}
Show that in a typical periodic elliptic billiard there are accelerating orbits.
\end{quote}
We take typical to mean open and dense in the smooth topology on the motions \eqref{wall} of fixed period.
This concerns the table, not the measure of accelerating initial states.

Indeed, choose a maximum $t_*$ of $e$ and add $\delta\cos(2\pi(t-t_*)/T)$ to $e$.
For small $\delta>0$ the new eccentricity stays in $(0,1)$ and has strictly negative second derivative at that maximum.
Recovering $b$ gives an arbitrarily small smooth perturbation that leaves the center and axis directions unchanged.
The maximum persists under small $C^2$ perturbations because the second derivative stays negative nearby and the first derivative changes sign there.
This proves typicality even with fixed center and fixed axis directions.
If the angle can vary, add $\eta\sin(2\pi(t-t_*)/T)$ to it.
All but one value of $\eta$ give nonzero angular velocity at the maximum. This condition also persists.

\subsection{From one excursion to an accelerating orbit}
Koiller and collaborators \cite{K} studied static and time-dependent perturbations of the elliptic billiard.
For a harmonically driven ellipse, Lenz, Diakonos and Schmelcher \cite[Fig.~4]{L} observed growth in the mean speed.
They followed $1000$ trajectories for $10^7$ collisions each.
The question here concerns a single trajectory at all sufficiently large times.
Leonel and Bunimovich \cite{LB} studied suppression of acceleration by inelastic collisions. Here collisions are elastic in the wall frame.
Gelfreich and Turaev \cite[pp.~4--5]{GT} switch between two periodic orbits along transverse connections in the frozen billiard.
In a frozen ellipse the focal separatrices coincide.
The exponential upper bound of Gelfreich, Rom-Kedar and Turaev \cite[Theorem~1]{G} applies while the trajectory exists.

Dettmann, Fain and Turaev proved escape for a nonzero quartic deformation of the ellipse \cite[Theorem~1.1]{DFT}.
For the exact ellipse with fixed axes they proved a transverse intersection \cite[Theorem~1.2]{DFT}.
One such intersection does not tell us how to repeat the excursion with a gain in speed.
We use the same saddle on the major axis.
At a critical eccentricity we need to distinguish incoming states that the leading splitting does not separate.

Constant eccentricity requires a distinction between most initial states and every initial state.
The discussion in \cite[p.~19]{Dol} suggests that the boundedness result for a breathing circle extends to ellipses of constant eccentricity and constant angular velocity.
Itin and Neishtadt \cite[p.~63]{IN} discuss invariant tori for most of phase space, not a bound for every orbit.
For example, take a fixed center, semiaxes $2+\cos t$ and $\tfrac45(2+\cos t)$, and angle $t$.
The eccentricity is $3/5$ and the angular velocity is constant.
The analytic classification above gives an accelerating orbit because the semiaxes vary.
It gives no estimate for the measure of such orbits.

\subsection{How the proof uses the impact times}
In a stationary ellipse a ray through one focus reflects through the other.
Successive such chords can leave a neighborhood of the major axis and return to it.
We use this excursion twice: to calculate the work of the moving wall and to match the returning direction to the next excursion.
The two requirements concern the same trajectory.

At a turn with fixed axes, freezing the rate of change of eccentricity at the turn gives zero work from the shape change.
Instead we keep the time of each reflection relative to the turn.
The mean of these times with geometric weights determines the leading energy transfer.
Their variance enters the direction equation after we eliminate the mean.
We continue the frozen polygon parameter, not the motion of the table, to complex values to exclude cancellation.

Between excursions the particle spends many collisions near the major axis.
A small change in speed changes the return time. We use this dependence to match all the waits in a finite sequence at once.
Compactness then gives a single orbit for an infinite sequence.
When the axes rotate at the turn, a whole interval of phases admits favorable excursions.
Repeated short waits in this interval give the faster rate.
For analytic motions the remaining task is to find a gain at a flat extremum or at constant eccentricity.
The gain can then decrease with speed, so we choose the length of each wait according to its size.

\subsection{The bounded direction of Theorem~\ref{analytic}}\label{rigid-bound}
For uniform rotation we derive the invariant of Batisti\'c \cite[Sec.~V, Eq.~(29)]{Bat}.

Put the fixed center at the origin. Suppose the semiaxes and $\Omega=\dot\phi$ are constant.
Let $J$ denote rotation by $\pi/2$ and put $U(x)=\Omega Jx$.
On a free flight, $(Jv)\cdot v=0$, so
\[
 H=\tfrac12|v|^2-U(x)\cdot v
   =\tfrac12|v-U(x)|^2-\tfrac12|U(x)|^2
\]
is constant. At the wall $U$ and $w$ have the same normal component.
The reflection preserves $|v-U|$, hence also $H$.
Since $|x|\le a$, the initial value $H_0$ gives
\[
 |v|\le |\Omega|a+\sqrt{2H_0+\Omega^2a^2}.
\]
This bound holds on every finite collision sequence and passes to limiting states by continuity.
Any continuation from such a state by the same law preserves the bound.

\section{The collision map at high speed}\label{collision}

We remove the translation, rotation and common scale of the ellipse.
The new clock makes the remaining free motion close to straight flight over a single chord.
Set
\[
 x=c+aR_\phi q,\qquad du=dt/a^2,\qquad
 Q(\theta,u)=(\cos\theta,b(u)\sin\theta).
\]
We view functions of $t$ as functions of $u$ by composition with the inverse clock.
Write $\mathcal T$ for the period in $u$ of the oriented motion.
A prime denotes differentiation in $u$ unless we specify another argument.
Put
\[
 \omega=\phi'=a^2\dot\phi,\quad \kappa=a^3\ddot a,\quad
 g=a^3 R_\phi^T\ddot c,\quad V(q,u)=\tfrac12\kappa|q|^2+g\cdot q.
\]
In particular, constant $\omega$ need not mean constant laboratory angular velocity.

\subsection{Two quantities that agree across a reflection}
Up to endpoint terms and a function of time, the kinetic action becomes $\int L\,du$, where
\begin{equation}\label{lag}
 L=\tfrac12|q'+\omega Jq|^2-V,\qquad p=q'+\omega Jq.
\end{equation}
Indeed, integration by parts changes the integral of $\dot c\cdot(\dot x-\dot c)$ in laboratory time to $-\int g\cdot q\,du$ plus endpoint terms.
The remaining square in the new clock is $|p+a\dot a q|^2/2$.
Its cross term is $a\dot a(|q|^2)'/2$.
Since $(a\dot a)'=a^2\dot a^2+\kappa$, integration by parts cancels the squared dilation term and leaves $-\kappa|q|^2/2$.
The endpoint terms cancel at shared vertices because position and time agree.

The Hamiltonian and the laboratory velocity are
\[
 H=\tfrac12|p|^2-\omega p\cdot Jq+V,\qquad
 v=\dot c+R_\phi(\dot a q+p/a).
\]
Restrict $p\cdot dq-H\,du$ to the wall. This gives
\begin{equation}\label{primitive}
 \lambda=P\,d\theta-E\,du,\qquad P=p\cdot Q_\theta,\qquad E=H-p\cdot Q_u.
\end{equation}
Put $W=\omega JQ+Q_u$. The velocity relative to the material point at fixed $\theta$ is $R_\phi(p-W)/a$.
Now
\[
 E=\tfrac12|p-W|^2+V-\tfrac12|W|^2.
\]
Thus $P$ fixes the tangential component of $p-W$, and $E$ then fixes the magnitude of its normal component.
At a transverse impact the two signs give exactly the incoming and outgoing solutions of the collision law.
In particular, equality of both coefficients suffices to join two flights with the correct normal signs.

Let $F$ take one outgoing state to the next. On a smooth branch of transverse first returns, let $S$ denote the integral of $L$ along the flight.
Integration by parts on a solution gives the endpoint variation $p\cdot\delta q-H\delta u$ at arrival minus that at departure.
Reflection preserves \eqref{primitive}, so $F^*\lambda-\lambda=dS$.
The first flight specifies its duration uniquely even on the time circle. Periodicity therefore makes $S$ single valued there.
This proves exactness, not only preservation of $d\lambda$.
For a fixed reference phase $u_*$ and scale $\varepsilon>0$, the fast clock $z=(u-u_*)/\varepsilon$ gives
\[
 \varepsilon\lambda=\varepsilon P\,d\theta-\varepsilon^2 E\,dz.
\]

\subsection{The first return at infinite speed}
Use $r=(2E)^{-1/2}$ and the outgoing direction $D=p/|p|$ at large positive $E$.
For one flight starting at $u_0$, hold the initial $r$ fixed and set $y=rp$, $\zeta=(u-u_0)/r$.
The positive root at departure is
\[
 |y|=rD\cdot W+\sqrt{1+r^2((D\cdot W)^2-2V)}.
\]
Hamilton's equations give
\[
 \frac{dq}{d\zeta}=y-r\omega Jq,\qquad
 \frac{dy}{d\zeta}=-r\omega Jy-r^2\nabla_q V.
\]
At $r=0$ these equations give unit speed in the frozen ellipse.

On any compact family of transverse frozen chords of positive length $\ell$, the first return extends smoothly to $r=0$ and satisfies
\begin{equation}\label{first-return}
 u_1=u_0+r\ell+O(r^2),\qquad r_1=r+O(r^2).
\end{equation}
Indeed, along each frozen chord the function $q_1^2+q_2^2/b^2-1$ has simple zeros at both ends and is negative between them.
Uniform monotonicity near the ends and strict negativity on the remaining compact interval exclude earlier hits for small $r$.
The implicit function theorem gives the arrival time $\ell+O(r)$ in $\zeta$.
Reflection reverses the normal component of $y-rW$ and is smooth in these variables.
At arrival $2r^2E_1=1+O(r)$, so $r_1=r/\sqrt{2r^2E_1}$ has the stated smooth extension.
The formulas extend locally through zero, and backward flight after undoing reflection gives the smooth inverse.
All Taylor estimates here hold with any fixed number of derivatives in the frozen data.
In particular the laboratory duration and speed are comparable to $r$ and $1/r$, respectively, uniformly on this family.

\subsection{The frozen excursion}\label{polygon}
Fix the phase $u_*$ and evaluate $b,e$ there. Set $h=\log((1+e)/(1-e))$.
For signs $\sigma,\rho\in\{-1,1\}$ and real parameters $s,\tau$ define, for $n\in\mathbb Z$,
\begin{align}
 X_n&=\tanh(s+nh),\qquad Y_n=1/\cosh(s+nh),\notag\\
 q_n&=(-1)^n(\sigma X_n,\rho bY_n),\qquad U_n=2n-eX_n,\label{focal}\\
 z_n&=\tau+U_n,\qquad \ell_n=U_{n+1}-U_n.\notag
\end{align}
These are the vertices, impact times and chord lengths of a unit speed billiard orbit.
To see this, remove the signs and parity at vertex $n$ by reflecting coordinates.
The two successive vertices become $(X,bY)$ and $(-X_+,-bY_+)$, where the subscript $+$ denotes the next index.
With $B=1+e^2+2eX$, addition of hyperbolic arguments gives
\[
 X_+=\frac{(1+e^2)X+2e}{B},\qquad Y_+=\frac{b^2Y}{B}.
\]
The vectors from $(-e,0)$ to the second and first vertices thus have ratio $-b^2/B$.
Their lengths are $1-eX_+$ and $1+eX$, with sum $\ell_n$.
The focus alternates in the original coordinates.
At each vertex the two unit vectors from the foci sum to a normal, by differentiation of the constant sum of distances.
This gives reflection, and both foci lie strictly inside, so the hits are transverse.

Both tails approach axial chords exponentially, since $Y_n=O(\exp(-|n|h))$ for bounded $s$.
The same decay holds after any fixed number of $s$ derivatives of the deviations.
As $e$ stays in a compact subinterval of $(0,1)$, the tails and the remaining compact family satisfy the uniform first return estimates above.
At vertex zero the angle satisfies $\partial_s\theta_0=-\sigma\rho Y_0$ and $\partial_\tau z_0=1$.
Thus $(s,\tau)$ give local coordinates for the central impact position and time.

\section{Coordinates near the major axis}\label{collar}

For the moving table a particle aimed along the major axis need not return along it.
We first find the invariant surface that replaces the axial orbit as the phase and speed vary.
There are two components, one at each tip. Each collision interchanges them.

\begin{lemma}\label{center}
For each finite $k\ge8$, on a sufficiently small collar of $r=0$ there are locally invariant $C^{k+3}$ graphs over $(u,r)$.
At zero they consist of the axial states. The restricted map satisfies
\begin{equation}\label{axial-step}
 u_1=u+2r+O(r^3),\qquad E_1=E+O(r),\qquad r_1=r+O(r^4).
\end{equation}
\end{lemma}

\begin{proof}
At either tip use transverse height $v$ and vertical direction component $w$, with horizontal distance measured towards the opposite tip.
For the frozen table the linear flight sends $(v,w)$ to $(v+2w,w)$.
At height $v_1$ the vertical component of the unit outer normal is $v_1/b^2$ to first order.
Reflection therefore subtracts $2(v+2w)/b^2$ from the vertical component of direction.
The matrix has determinant one and trace $2-4/b^2$.
Its eigenvalues are $-\exp(-h)$ and $-\exp(h)$, with $h$ as in \eqref{focal}.
Both eigenvectors admit first component one, so they give smooth periodic coordinates $x,y$ in that order.
Choose $\lambda_0$ strictly between $\max_u\exp(-h(u))$ and one.

To control derivatives of the phase shear, put $r=\delta R$ with $\delta>0$ small.
Use a circle of length six for $R$ and the base $d=(u,R)$ on each component.
On $|R|<2$ subtract the frozen map at the same base from the rescaled map, using lifts for base differences.
Multiply this difference by a smooth cutoff equal to one on $|R|\le1$ and zero near and beyond $|R|=2$.
Add the result back to the frozen map.
By \eqref{first-return}, the radial difference before cutoff is $O(\delta^2 R^2)/\delta$.
Thus the perturbation is $O(\delta)$ in every fixed smooth norm, including base derivatives.
Only the region where the cutoff is one will describe physical flights.

Write the resulting map as $(C,S,U)(d,x,y)$, suppressing the interchange of components.
Solve $y_1=U(d,x,y)$ for $y=T(d,x,y_1)$.
At the frozen zero section the normal derivatives are diagonal before this inversion.
Hence in a common small box each of $S,T$ has sum of absolute normal partial derivatives less than $\lambda_0$.
Their base derivatives are $O(\delta+|x|+|y|)$, using $y_1$ instead of $y$ for $T$.
Their values at zero normal arguments are $O(\delta)$.

For a trial graph $G=(A,B)$ set $f(d)=C(d,A(d),B(d))$.
Define the new graph by
\begin{align*}
 \widetilde A\circ f&=S(d,A,B),&
 \widetilde B&=T(d,A,B\circ f).
\end{align*}
A fixed graph is invariant. Use maximum component norms and the associated operator norms.
Impose a slope bound $\eta<1$ and a value bound $\rho$ much smaller than $\eta$.
On lifts $f$ differs from the identity by a periodic function of Lipschitz constant $O(\delta)$.
Thus it is invertible by contraction, with $Df,Df^{-1}=I+O(\delta)$.
The new values and slopes are bounded respectively by
\[
 \lambda_0\rho+O(\delta),\qquad
 \lambda_0\eta(1+O(\delta))+O(\rho+\delta).
\]
Choose $\rho$ and then $\delta$ small enough to preserve both bounds.
Changes in $f$ and $f^{-1}$ cost $O(\delta)$ times the uniform graph difference, since the normal partials of $C$ are $O(\delta)$.
The slope bounds control evaluation at these shifted arguments. Thus the operation contracts in uniform norm by $\lambda_0+O(\delta)$.

Iterate from zero. For order $j\ge2$ let $M_j=\|D^jG\|_\infty$.
The only order $j$ graph term in $D^jf$ is $C_{(x,y)}D^jG$.
In $D^j(\widetilde A\circ f)$ the top terms are $D^j\widetilde A(f)(Df)^{\otimes j}$ and $D\widetilde A(f)D^jf$.
The same rule applies to $B\circ f$.
Solving the first equation with $Df^{-1}$ and using the normal row bounds in both equations gives
\[
 \widetilde M_j\le (\lambda_0+O_j(\delta))M_j+K_j,
\]
where $K_j$ depends only on lower derivative bounds of the input and output and the fixed map bounds.
Reduce $\delta$ for all $j\le k+4$. Induction gives uniform bounds through that order.
Compactness by equicontinuity through order $k+3$ identifies a smoothness class $C^{k+3}$ for the uniform limit.
Every iterate vanishes at $R=0$, since the frozen axial states map to each other there.

Return to fixed $\delta$ and physical $r$. On the graph the height and vertical direction component are $O(r)$.
Consequently $D\cdot W=O(r)$ at departure: $W$ has horizontal component $O(r)$ and vertical component $O(1)$.
The modulus formula gives $|rp|=1+O(r^2)$.
Throughout the bounded scaled flight the vertical components of $q,y=rp$ stay $O(r)$ by the scaled equations.
Here $y$ denotes scaled momentum, not the expanding coordinate.
Thus the horizontal derivative of $y$ is $O(r^2)$ and the horizontal flight velocity in $\zeta$ is $\pm1+O(r^2)$.
The endpoints have horizontal separation $2+O(r^2)$. This proves the phase estimate.
Along the flight $dH/du=-\omega' p\cdot Jq+V_u=O(1)$, and $p\cdot Q_u=O(r)$ at both ends.
Equation~\eqref{primitive} gives the energy estimate, and $dr/dE=-r^3$ gives the last bound.
\end{proof}

\subsection{Following a specified axial trajectory}
We need more than convergence to the axial surface. The limiting trajectory on that surface must have a specified phase and energy.

\begin{lemma}\label{fibers}
For each fixed $k\ge8$ there are local $C^k$ coordinates $(d,x,y)$ with $d=(u,r)$ on the axial surface.
Write $f$ for the map on that surface. In these coordinates the collision map has the form
\begin{equation}\label{product}
 d_1=f(d)+xyG(d,x,y),\qquad x_1=xA(d,x,y),\qquad y_1=yB(d,x,y).
\end{equation}
We have $|A|,|B|^{-1}\le\lambda<1$. The coefficients have bounded derivatives through order $k-2$.
The phase and radius measured at the actual collision satisfy
\begin{equation}\label{physical-radius}
 u_{\rm hit}=u+rG_1(d,x,y),\qquad r_{\rm hit}=r+r^2G_2(d,x,y)
\end{equation}
with the same regularity for $G_1,G_2$.
\end{lemma}

\begin{proof}
First use $d=(u,R)$ and the cutoff from Lemma~\ref{center}.
Subtract the invariant graph from the normal coordinates at both departure and arrival.
Solve the expanding equation for the old $y$ to write
\[
 x_1=L(d,x,y_1),\qquad y=T(d,x,y_1),\qquad d_1=D(d,x,y_1).
\]
At $x=y_1=0$ these functions equal $0,0,f(d)$ respectively.
For some $\lambda_0<\lambda<1$ the full derivative row sums of $L,T$ are below $\lambda$.
Indeed, subtracting the graph changes the normal rows by $O(\rho+\eta)$ in the notation of Lemma~\ref{center}.
The expanding partial stays away from zero. Implicit differentiation thus preserves the strict bounds after shrinking the box and the graph bounds.
Also $D-d=O(\delta)$ in $C^1$. The inverse has the same properties with the two normal roles exchanged.

Fix $d$ and put $d_n=f^n(d)$. Prescribe $x_0=t$ and seek a forward orbit $(d_n+w_n,x_n,y_n)$ whose deviations decay.
Use lifts for base differences and set
\[
 K(d,w,x,Y)=D(d+w,x,Y)-f(d)-w.
\]
This function vanishes at zero deviations and its deviation derivatives are $O(\delta)$.
For $n\ge0$ iterate the following assignments simultaneously, using the previous sequence on the right:
\begin{align*}
 x_0&=t,& x_{n+1}&=L(d_n+w_n,x_n,y_{n+1}),\\
 y_n&=T(d_n+w_n,x_n,y_{n+1}),&
 w_n&=-\sum_{i\ge n}K(d_i,w_i,x_i,y_{i+1}).
\end{align*}
Consecutive differences of the sums give the base equation.
Choose $\lambda<q<1$. With norm $\sup_n q^{-n}\max(|w_n|,|x_n|,|y_n|)$ the Lipschitz constant is at most
\[
 \max\{\lambda/q,C\delta/(1-q)\}<1.
\]
The separate assignment of $x_0$ preserves a small closed ball of radius $b_0$ for $|t|\le b_0$.
Contraction gives a unique solution. Its shift has norm at most $qb_0$, so uniqueness identifies the shift with the solution for $(f(d),x_1)$.

We give the derivative estimates because the base orbit also varies with the initial point.
Choose $\mu>1$ with $q\mu^{k+1}<1$. Reduce $\delta$ so that $\|Df^{\pm1}\|<\mu$ and the contraction bound holds for every weight $q_j=q\mu^j$, $0\le j\le k+1$.
Then $\|D^j d_n\|\le C_j\mu^{jn}$ for $j\ge1$ through this order.
For $j=1$ multiply the first derivatives. At higher orders the recurrence has linear factor bounded by $\mu$ and forcing bounded by $C_j\mu^{jn}$ by induction.
Summing the geometric progression gives the bound.

Start the sequence iteration at zero. Its order $j$ derivatives in $(d,t)$ are uniformly bounded at index $n$ by $C_j q_j^n$.
For the induction, the highest deviation derivatives enter through the same linearized contraction, now at weight $q_j$.
In each remaining chain rule term the derivative orders total $j$, costing at most $C_j\mu^{jn}$.
A differentiated deviation contributes a further $q^n$ by induction.
If only base derivatives occur, the coefficient vanishes at zero deviations because $L,T,K$ vanish there for every base.
One extra bounded derivative then supplies the same $q^n$.
The tail sum costs at most $(1-q_j)^{-1}$, which also justifies differentiation term by term at each iterate.
The initial assignment has bounded derivatives. Thus each weighted derivative norm obeys a strict linear contraction bound plus a fixed constant.
Equicontinuity through order $k$ and uniform convergence give joint $C^k$ dependence at each index, with the stated bounds through order $k$.

The initial states give the stable family. Apply the construction to the inverse for the unstable family.
At $R=0$ the base deviations vanish identically, since the frozen map preserves the base even off the axis.
The tangent lines at the axial states are the two frozen eigenlines: the differentiated sequences decay in the corresponding time directions.
In graph coordinates add the two initial displacements to their common axial state.
The derivative at the frozen axial state is invertible by these tangent lines and the identity on the base.
Compactness gives a common smaller chart. On each coordinate face the shift identity gives exactly the prescribed base map.
The base error therefore has a factor $xy$ by integrating its mixed derivative over the rectangle from $(0,0)$ to $(x,y)$.
Face invariance gives the two single factors in \eqref{product}. The frozen eigenvalues and continuity give the strict bounds after shrinking again.

Return to $r=\delta R$ with $\delta$ fixed. On each family $r_{\rm hit}=0$ and $u_{\rm hit}=u$ at $r=0$.
Differentiate the radius identity along a family there. By \eqref{first-return} the actual radial derivative is unchanged after one hit.
The base radial derivative is one, and the phase and fiber derivatives of $r_{\rm hit}$ vanish on this slice.
Thus $\partial_r r_{\rm hit}$ at a fiber point equals its value at the next fiber point in the contracting direction.
Iteration and continuity give one, its value on the axis. Addition of displacements preserves this identity.
Taylor division now gives \eqref{physical-radius}.
\end{proof}

In particular, rescale both radii by a common band width $\varepsilon$ and put $r=\varepsilon v$.
The actual scaled radius is $v+\varepsilon v^2G_2$ and the phase is $u+\varepsilon vG_1$.
On bounded bands the limiting base block is the identity, with zero derivatives in the normal variables.
The normal block stays invertible on a smaller box. Differentiating the inverse identity gives uniform inverse bounds through order $k-2$.
The cutoff scale $\delta$ does not shrink with $\varepsilon$.

\section{Matching at the central collision}\label{matching}

Put $u=u_*+\varepsilon z$, $\pi=\varepsilon p$ and $\mathcal E=\varepsilon^2 E$.
Multiplication of the action by $\varepsilon$ gives the Lagrangian and wall covector
\begin{equation}\label{scaled}
 \mathcal L_\varepsilon=\tfrac12|q_z+\varepsilon\omega Jq|^2-\varepsilon^2 V,
 \qquad \Pi=(\pi\cdot Q_\theta,-\mathcal E)
\end{equation}
in the clock $z$ and wall coordinates $(\theta,z)$.
Prescribe the central angle $\theta_0$ from \eqref{focal} and central time $z_0=\tau-eX_0$.
The actual position is $Q(\theta_0,u_*+\varepsilon z_0)$, not necessarily the frozen vertex.

\subsection{The two axial clocks}
Use the unstable family for the past half and the stable family for the future half.
Their axial trajectories have phases $u_-,u_+$ and scaled energies $l_-,l_+$ at index zero.
These labels describe the axial states, not the actual central collision.
For constant labels $l_\pm$ near $1/2$, the central prescription determines both halves locally near the chosen polygon.
For $l_\pm=1/2+O(\varepsilon)$ we have
\begin{equation}\label{offsets}
 u_-=u_*+\varepsilon(\tau+e+O(\varepsilon)),\qquad
 u_+=u_*+\varepsilon(\tau-e+O(\varepsilon)).
\end{equation}
The errors inside parentheses hold in $C^1(s,\tau)$, also for labels with $C^1$ distance $O(\varepsilon)$ from $1/2$ as functions of their axial phase.

To prove this, restrict $s,\tau$ to compact intervals. Choose $N$ so that both frozen tails from $\pm N$ lie inside the boxes of Lemma~\ref{fibers}.
They belong to the respective families by uniqueness in the weighted sequence construction: their decay rate $\exp(-h)$ is smaller than its weight $q$.
Start the axial state at index zero with radius $\varepsilon/\sqrt{2l_\pm}$ and unknown phase.
Transport it by $f^{\pm N}$, choose a point on its fiber and transport that point back to index zero by $F^{\mp N}$.
Only finitely many transverse maps enter this construction.

At zero scale the resulting slow time equals the axial phase independently of the fiber parameter.
The derivative of the central angle along the fiber is nonzero.
Indeed varying $s$ at fixed phase traces this fiber at the tail and gives $\partial_s\theta_0=-\sigma\rho Y_0\ne0$ after transport.
The implicit function theorem therefore solves for the fiber parameter and axial phase from the central angle and slow time.
Compactness gives uniform local bounds. The scaled momentum is regular since \eqref{physical-radius} gives
\[
 \varepsilon/r_{\rm hit}=(\varepsilon/r)/(1+rG_2)
\]
at the tail, and the scaled base radius stays positive through the finite transport.
The quotient $Z_\pm=(u_\pm-u_*)/\varepsilon$ extends by integrating the scale derivative of the numerator along the segment from zero to $\varepsilon$.
This costs one derivative. Taking $k\ge20$ leaves at least six joint derivatives of $Z_\pm$ and the central covectors in $(s,\tau,u_*,l_\pm,\varepsilon)$.

Set $l_\pm=1/2$. For each fixed index $n$ on the corresponding half the limiting fast time is $\tau+2n-eX_n$ by the chord lengths.
The axial fast time tends to $Z_\pm(0)+2n$ by \eqref{axial-step}.
On the tail their difference is $(r/\varepsilon)G_1$ at that index.
The limiting ratio is one. The limiting $G_1$ tends to zero towards the corresponding infinity since it vanishes on the axis and the fiber contracts.
Thus $Z_-(0)=\tau+e$ and $Z_+(0)=\tau-e$.
We took the scale limit first. No estimate over infinitely many flights at positive scale enters this computation.
Taylor expansion gives \eqref{offsets} for constant labels.
For a label $l(u)$ substitute $l(u_*+\varepsilon Z)$ into the constant-label formula for $Z$.
The right side has $Z$ derivative $O(\varepsilon^2)$, so implicit differentiation gives the same estimate.

Write $\Pi_-,\Pi_+$ for the two central covectors. Pull their difference back to $(s,\tau)$:
\[
 \Delta=(\Pi_--\Pi_+)\,D_{s,\tau}(\theta_0,z_0).
\]
This expression evaluates the covectors on variations of the common impact, without differentiating the labels.
The coordinate derivative is invertible, so $\Delta=0$ is precisely the reflection condition by \eqref{primitive}.

\subsection{Differentiate a finite excursion first}
Take constant labels $l_\pm=1/2+\varepsilon^j d_\pm$ with bounded $d_\pm$.
We use $j=1$ at any phase and $j=2$ when $e'(u_*)=\omega(u_*)=0$.
Write $[i]$ for the Taylor coefficient of degree $i$ in $\varepsilon$.
For a finite list $Z$ of angles and fast times from $-N$ through $N$, let $S_\varepsilon(Z)$ sum the flight actions of \eqref{scaled}.
Each flight depends smoothly on its endpoints near the frozen polygon.
Indeed, at zero scale the derivative of final position with respect to initial velocity is the positive duration times the identity.
The implicit function theorem applies for each fixed $N$.

Let $Z^0$ be the frozen list. We claim that for $\xi=s,\tau$,
\begin{equation}\label{finite-variation}
 [j]\Delta_\xi=\lim_{N\to\infty}\partial_\xi\big([j]S_\varepsilon(Z^0)\big)
 +(d_+-d_-)\partial_\xi\tau.
\end{equation}
The coefficient on the right holds the list fixed while varying the scale.
The derivative then varies the frozen list. Only the derivative of this action coefficient needs to converge.

\paragraph{Bounds on the tails.}
For each fixed index use the actual half orbit to define the Taylor coefficients at zero.
The local axial map in slow phase and scaled energy is the identity at zero scale, apart from the tip interchange.
Its energy increment is $O(\varepsilon^3)$ by \eqref{axial-step}, in either time direction.
Thus the axial energy coefficients through degree two stay constant along each half.
All axial coefficients needed below grow at most polynomially in $|n|$.
Indeed each step adds to a coefficient a polynomial in lower coefficients with bounded factors, by Taylor expansion about the identity map.
Induction and summation give the assertion. Fast time uses one extra slow phase coefficient.

In the contracting direction on either family, the scalar fiber map vanishes at zero fiber coordinate.
Shrink the chart so that its fiber derivative has modulus at most $\lambda'<1$ by continuity at the frozen axis.
The frozen fiber coordinate decays as $O((\lambda')^{|n|})$.
Each higher coefficient satisfies a linear recurrence with multiplier bounded by $\lambda'$.
Each forcing term contains a lower fiber coefficient or a pure parameter derivative of the map at the frozen fiber point.
The latter vanishes at zero fiber coordinate and thus decays at the same rate.
Summing the recurrence gives a polynomial times $(\lambda')^{|n|}$ by induction.
These arguments also apply after central differentiation by counting the derivatives in the recurrence.
By \eqref{physical-radius}, the scaled collision energy minus its axial value vanishes on the axis and is smooth in the scaled variables.
Its coefficients obey the same decay bound. The remaining collision coordinates and covectors have at most polynomial growth at each required order.

\paragraph{Why the first displacement vanishes for $j=2$.}
At each fixed index the wall and \eqref{scaled} have no explicit linear term in the scale.
The first variation therefore follows the frozen linearized map.
The energy variation is constant on each half and tends to zero by the tail bounds, so it vanishes.
At fixed unit speed the frozen map preserves area in angle and tangential momentum.
Indeed the chord length has endpoint derivatives equal to the signed tangential momenta, and taking an exterior derivative gives area preservation.
The determinant of the first variation in these coordinates and the polygon tangent $\partial_s$ is therefore constant on each half.
It tends to zero because the tangent decays exponentially and the variation grows at most polynomially.
At the central vertex the variation fixes the angle, whereas the tangent changes it.
Hence the variation vanishes there and, by invertibility, along each half.
The flight durations now have zero first variation, as does the prescribed central time.
Thus $[1]Z=0$ for the actual list and $[1]\Delta=0$.

\paragraph{The boundary sign.}
Set $T_\xi=\partial_\xi Z^0$, $Z_j^*=[j]Z$, and use $[a]_{-N}^{N}=a_N-a_{-N}$ for endpoint differences.
Apply the action derivative at the actual list to the fixed vector $T_\xi$.
Stationarity at all interior vertices except the join gives
\[
 D S_\varepsilon(Z)T_\xi=\Delta_\xi+[\Pi T_\xi]_{-N}^{N}.
\]
At order $j$ the only displacement term on the left is $D^2S_0(Z^0)(Z_j^*,T_\xi)$, since all lower positive displacement orders vanish.
Differentiate frozen stationarity $DS_0(Z^0)Z_j^*=[\Pi^0 Z_j^*]_{-N}^{N}$ with $Z_j^*$ held fixed.
Symmetry of the Hessian gives
\[
 [j]\Delta_\xi=\partial_\xi([j]S_\varepsilon(Z^0))
 +\big[(\partial_\xi\Pi^0)Z_j^*-([j]\Pi)T_\xi\big]_{-N}^{N}.
\]
Here $[j]\Pi$ includes the endpoint displacement.
The frozen energy is constant and the frozen tangential momentum decays exponentially with its derivatives.
Thus the first product tends to zero. The angle component of $T_\xi$ decays exponentially and its time component tends to $\partial_\xi\tau$.
The time component of $[j]\Pi$ tends to $-d_\pm$ at the corresponding end.
This proves \eqref{finite-variation}, including one further central derivative by the same estimates.
For a stationary wall, direct subtraction of the negative energies gives the same positive sign for a higher future label.
The central covectors do not depend on the truncation length. Their smoothness gives a uniform $C^1$ Taylor remainder of order $\varepsilon^{j+1}$ without any uniform remainder estimate for the long flights.

\subsection{The two action coefficients}
Evaluate the slow functions and their derivatives at $u_*$. Put
\[
 W_n=\frac{eY_n^2}{1-e^2X_n^2},\qquad A_n=\det(q_n,q_{n+1}),\qquad
 m_n=\tfrac12(z_n+z_{n+1}).
\]
With sums over all integers, define
\begin{align}
 P_1&=-2e'\sum_n W_n z_n+\omega\sum_n A_n,\label{first-action}\\
 P_2&=-e''\sum_n W_n z_n^2+\omega'\sum_n A_n m_n
 -\tfrac12 g\cdot\sum_n\ell_n(q_n+q_{n+1}).\label{second-action}
\end{align}
Use $P_2$ only when $e'=\omega=0$. In the respective cases we obtain
\begin{equation}\label{local-split}
 \varepsilon^{-j}\Delta=dP_j+(d_+-d_-)\,d\tau+O_{C^1}(\varepsilon),
\end{equation}
where the differential acts on $(s,\tau)$ alone.

To evaluate \eqref{finite-variation}, keep the angles and flight times fixed.
At degree $j$ the path variation in the kinetic action contributes only endpoint terms by stationarity.
Indeed, for $j=2$ the first path variation solves the free linear equation with zero endpoint data and thus vanishes.
At a vertex $q=(x,y)=q_n$, the incoming velocity minus the outgoing velocity is the sum of unit vectors from the two foci.
Its vertical component is $2y/(1-e^2x^2)$. At fixed angle, $\partial_e q=(0,-ey/(1-e^2))$.
The scalar product is $-2W_n$. The eccentricity coefficients are $e'z_n$ and $e''z_n^2/2$, respectively.
The two outer endpoint contributions vanish in the limit because $y$ decays exponentially even after two $s$ derivatives.

On a straight flight, $q_z\cdot Jq=\det(q,q_z)=A_n/\ell_n$.
Integrating against $\omega$ or $\omega'z$ gives the displayed rotation terms with positive sign.
When $\omega(u_*)=0$, the square of the rotation velocity starts at degree four.
The average position on the flight is $(q_n+q_{n+1})/2$, which gives the linear potential term.

The quadratic potential requires care because its action need not converge.
Cut each chord at its focus. Pair the pieces that meet at each interior vertex $q=(x,y)$.
Their lengths are $1\mp ex$ for the foci $(\pm e,0)$.
Linear interpolation gives the respective means of squared radius as $(|q|^2+e^2\pm ex)/3$.
Thus the integral over the pair is
\[
 \tfrac23(|q|^2+e^2-e^2x^2)=\tfrac23
\]
by the ellipse equation. The two unpaired pieces have no $\tau$ dependence and their first two $s$ derivatives tend to zero.
Hence the differential discards the entire quadratic contribution before we pass to the limit.
In the other terms, $W_n$, $A_n$ and $q_n+q_{n+1}$ decay exponentially with two derivatives by \eqref{focal}.
The remaining factors grow at most polynomially on compact parameter sets. This justifies both differentiations, including the mixed derivative, and proves \eqref{local-split}.

\paragraph{Labels that depend on the projected time.}
On either half replace the constant $l_0=1/2+\varepsilon^j d_\pm$ by $l=l_0+r(Z_\pm)$.
Assume $\|r\|_{C^1}=o(\varepsilon^j)$ on a window containing the projected times with a fixed margin.
Since $\partial_l Z_\pm$ is bounded, the right side contracts a small fixed interval about $l_0$ into itself.
At the fixed point,
\[
 \partial_\xi l=\frac{r'(Z_\pm)\partial_\xi Z_\pm}{1-r'(Z_\pm)\partial_l Z_\pm}
 =o(\varepsilon^j),
\]
where the numerator uses the partial derivative at fixed label.
Bounded mixed derivatives of the central covectors now give a change of $o(\varepsilon^j)$ in $C^1$ before rescaling.
Thus \eqref{local-split} holds with remainder $o_{C^1}(1)$ for these labels.

\section{A positive gain at a turning point}
\subsection{When the angular velocity vanishes}
Suppose $e'=\omega=0$ and write $\alpha=e''\ne0$, $\beta=\omega'$ at $u_*$.
We need a positive difference between the future and past labels, not just a zero of the splitting.

\begin{lemma}\label{turn-gain}
For some signs $\sigma,\rho$ and some $d>0$, the function $P_2+d\tau$ has a nondegenerate critical point.
\end{lemma}
\begin{proof}
Since $\tanh(h/2)=e$, the addition formula gives
\[
 2W_n=\tanh(s+nh+h/2)-\tanh(s+nh-h/2).
\]
Thus $\sum_n W_n=1$ by telescoping. Define
\begin{align*}
 m&=\sum_n W_n U_n, & k&=\sum_n W_n U_n^2,\\
 \mathcal A&=\sum_n A_n, & \mathcal D&=\sum_n A_n(U_n+U_{n+1})/2.
\end{align*}
Let $\mathcal G$ denote the last term of \eqref{second-action}. Completing the square gives
\begin{align*}
 P_2&=-\alpha(\tau+M)^2+D,\qquad M=m-\frac{\beta}{2\alpha}\mathcal A,\\
 D&=-\alpha(k-m^2)+\beta(\mathcal D-m\mathcal A)
 +\frac{\beta^2}{4\alpha}\mathcal A^2+\mathcal G.
\end{align*}
We first show that $D$ is nonconstant for at least one sign pair.

\paragraph{A pole in the polygon parameter.}
Only $s$ becomes complex. All derivatives of the motion remain fixed real numbers.
On compact sets the tails of $Y_n$ decay as $O(e^{-|n|h})$ and $X_n$ approaches $\pm1$ at twice that exponential rate.
Thus $1-e^2X_n^2$ stays away from zero in the tails.
The alternating signs cancel the limiting axial positions in $q_n+q_{n+1}$.
All series therefore converge normally off a locally finite set of poles, even with the polynomial factors in $n$.
The complement is connected, so a pole rules out constancy on the real line.

Put $\zeta=s-i\pi/2$. For $n\ne0$, $X_n$ tends to $\coth(nh)$ and $|e\coth(nh)|<1$ since $|nh|>h/2$.
At the remaining vertex, $X_0=\coth\zeta$ and $Y_0=-i/\sinh\zeta$.
Consequently $W_0\to1/e$ and $\zeta U_0\to-e$, whence
\[
 \zeta m\to-1,\qquad \zeta^2 k\to e,\qquad
 \zeta^2(k-m^2)\to e-1\ne0.
\]
Average $D$ over simultaneous reversal of both signs. This removes $\mathcal G$ and preserves all other terms.
If $\beta=0$, the average has a double pole, as required.

If $\beta\ne0$, subtract the average for $\sigma\rho=-1$ from that for $\sigma\rho=1$.
The difference is $2\beta(\mathcal D-m\mathcal A)$ evaluated at positive sign product.
Indeed, subtracting the hyperbolic sines over the common product of cosines gives
\[
 A_n=\sigma\rho b(X_{n+1}Y_n-X_nY_{n+1})
 =\sigma\rho be(Y_n+Y_{n+1}).
\]
Only $A_{-1}$ and $A_0$ have poles here. Each has residue $-ibe$ for positive sign product.
In $\mathcal D$ each carries the factor $U_0/2$ plus a regular term. Hence
\[
 \lim_{\zeta\to0}\zeta^2(\mathcal D-m\mathcal A)=(1-e/2)(-2ibe)\ne0.
\]
This proves the required nonconstancy for arbitrary center acceleration.

\paragraph{Choose the sign of the gain.}
Fix a pair with $D$ nonconstant. Under $s\mapsto s+2h$, the vertices reindex by two and $U_n$ becomes $U_{n+2}-4$.
Thus $M(s+2h)=M(s)-4$ and $D(s+2h)=D(s)$.
On any interval where $M'\ne0$, put $f=D'/M'$, with primes now denoting $s$ derivatives.
Such an interval exists by the shift of $M$.
If $f$ were constant there, analyticity would give $D'=cM'$ on the whole real line.
Integration over $2h$ forces $c=0$, a contradiction. Choose a point where both $f$ and $f'$ are nonzero.

Replacing $(s,\sigma,\rho)$ by $(-s,-\sigma,\rho)$ sends $q_n$ to $q_{-n}$ and $U_n$ to $-U_{-n}$.
Each edge reverses orientation and its midpoint time at $\tau=0$ changes sign.
Thus $m,\mathcal A$ change sign while $k,\mathcal D,\mathcal G$ stay fixed.
The new functions satisfy $\widetilde M(-s)=-M(s)$ and $\widetilde D(-s)=D(s)$.
Hence $\widetilde f(-s)=-f(s)$ and $\widetilde f'(-s)=f'(s)$.
Choose the branch with $d=f(s)>0$.

The $\tau$ equation gives $\tau=d/(2\alpha)-M(s)$.
The remaining equation is $D'-dM'=0$, whose derivative at the chosen point is $M'f'\ne0$.
In the coordinates $(s,\tau+M(s))$ the Hessian is diagonal there, with determinant $-2\alpha M'f'\ne0$.
\end{proof}

By \eqref{local-split}, the simple zero persists for small scales and label differences near $d$.
Indeed, use the limiting gradient as coordinates on a closed ball about zero.
In these coordinates the scaled splitting is the identity plus a perturbation with derivative norm below $1/2$ and value at zero below half the radius.
The negative perturbation contracts the ball into itself. Its fixed point gives a transverse zero, also for the variable labels above.

\subsection{When the angular velocity does not vanish}
Suppose $e'(u_c)=0$, $e''(u_c)\ne0$ and $\omega(u_c)\ne0$.
At degree one the time derivative of the action is independent of both central coordinates.
We therefore prescribe the incoming axial phase $u$ and solve for the outgoing energy instead.

\begin{lemma}\label{rotation-gain}
There is a closed interval $I$ of positive length on the side of $u_c$ where $e'>0$.
For either incoming tip, each $u\in I$ and each sufficiently large $R$, a connecting orbit has incoming axial data $(u,R^2/2)$ at index zero.
Its outgoing axial data at the same index satisfy
\[
 u_+=u-2e(u)/R+O(R^{-2}),\qquad
 \sqrt{2E_+}=R+2e'(u)+O(R^{-1}),
\]
where $E_+$ denotes the outgoing axial energy. The gain in this speed parameter is uniformly positive.
\end{lemma}
\begin{proof}
Take $u_*=u$, $\varepsilon=1/R$, $l_-=1/2$ and $l_+=1/2+\varepsilon d$.
By \eqref{offsets} and \eqref{local-split}, the equations $Z_-=0$, $\Delta_\tau/\varepsilon=0$, $\Delta_s/\varepsilon=0$ have limiting left sides
\[
 \tau+e(u),\qquad d-2e'(u),\qquad
 H(s,u)=-2e'(u)\partial_s m+\omega(u)\partial_s\mathcal A.
\]
Here $m$ and $\mathcal A$ use the eccentricity at $u$. The quotients extend smoothly to the order needed for one differentiation in all variables.
Indeed the numerators vanish at zero scale for every parameter, so integration of the scale derivative gives the extension.

At $u_c$ only the area term remains in $H$. The edge formula above gives
\[
 \mathcal A=2\sigma\rho be\,B(s),\qquad B(s)=\sum_n\frac1{\cosh(s+nh)}.
\]
This even function $B$ satisfies $B''(0)<0$. To see this, unfold its Fourier coefficient at $\xi=2\pi j/h$:
\[
 \widehat B_j=\frac1h\int_{\mathbb R}\frac{e^{-i\xi x}}{\cosh x}\,dx
 =\frac{\pi}{h\cosh(\pi\xi/2)}.
\]
Indeed, shift the contour up by $i\pi$. The vertical integrals vanish by exponential decay.
The reversed top integral equals $e^{\pi\xi}$ times the bottom integral, and the pole at $i\pi/2$ contributes $2\pi e^{\pi\xi/2}$ to their sum.
The coefficients decay exponentially. Twice differentiating the Fourier series at zero gives a strictly negative sum.

Thus $H(0,u_c)=0$ and $H_s(0,u_c)\ne0$.
The limiting Jacobian in $(\tau,d,s)$ is diagonal with entries $1,1,H_s$.
The implicit function theorem continues the root in $(u,\varepsilon)$ near $(u_c,0)$.
Choose a compact subinterval $I$ there with $\min_I e'>0$, possible because $e''(u_c)\ne0$.
Simultaneously reversing both signs exchanges the incoming tips and preserves the limiting system. Take the same interval for both branches.

Uniformly on $I$, $\tau=-e(u)+O(\varepsilon)$ and $d=2e'(u)+O(\varepsilon)$.
Substitution in $u_+=u+\varepsilon Z_+$ and $2E_+=R^2+2dR$ gives the assertions.
\end{proof}

The phase difference compares two projected states at the same index. It is not a negative flight time.
To repeat the gain we must control how a family of initial conditions passes from one excursion to the next.

\section{Repeating the gain during rotation}
\subsection{Recovering a whole interval after a wait}
Write $R=1/r$ for the axial speed parameter at the start of a wait and $\eta=1/R$.
Use base coordinates $c=(u,r/\eta)$ in \eqref{product}, retaining the tip as a discrete label.
The coefficient of $xy$ remains bounded in $C^1$ after this change.
Indeed, at $r=0$ the entire chart lies in the invariant slice $r_{\rm hit}=0$ by \eqref{physical-radius}.
Thus the radial component $G_r$ of $G$ vanishes there for $xy\ne0$, and hence everywhere on the slice by continuity.
Writing $v=r/\eta$, we have
\[
 \eta^{-1}G_r(u,\eta v,x,y)=v\int_0^1\partial_r G_r(u,t\eta v,x,y)\,dt.
\]
This gives the bound on every fixed bounded band.
Fix a constant $D>0$ and choose $\lambda<q<1$.
For a small fixed $a_0>0$ consider closed arcs
\begin{equation}\label{restart-arc}
 \begin{gathered}
 (c(y),X(y),y),\qquad |y|\le\eta^5,\\
 |X(0)|<a_0/2,\qquad \max(\|c'\|,|X'|)\le\eta^{-2}.
 \end{gathered}
\end{equation}
The radius at $c(0)$ is $\eta$ before rescaling.
For $A_0\log R\le n\le DR$, a subarc maps in $n$ hits to
\begin{equation}\label{wait-arc}
 (f^n(c(0)),0,t)+o_{C^1}(\eta^8),\qquad |t|\le a_0/2,
\end{equation}
with last coordinate exactly $t$. Here $A_0$ is sufficiently large and $f$ uses the rescaled base coordinates.

To prove this, prescribe $y_n=t$ and use arrays with
\[
 |x_i|\le a_0 q^i,\qquad |y_i|\le a_0 q^{n-i},\qquad 0\le i\le n.
\]
Use the maximum norm after dividing by the respective powers of $q$.
Given the normals, compute $c_0=c(y_0)$ and propagate the bases forward by \eqref{product}.
Choose $A_0$ so $a_0 q^n<\eta^5$. By \eqref{axial-step}, the reference orbit has radius $\eta+O_D(\eta^3)$ and $\|Df\|\le1+C\eta$ on the band.
The product term has size at most $Ca_0^2q^n$ at each step.
Hence the base errors and the operator norm of the base array derivative are bounded by
\[
 E_n=C_D(\eta^{-2}+n)q^n.
\]
Indeed, the initial variation costs at most $\eta^{-2}q^n$ per unit input.
Differentiating either normal factor in $xyG$ costs $O(a_0q^n)$ and the base multiplier is at most $1+C\eta+Ca_0^2q^n$.
Its products stay bounded since $n\eta\le D$ and $nq^n$ is bounded.
The same estimates up to a first exit keep the bases inside the band.

Update the array simultaneously by
\[
 x_0\gets X(y_0),\quad y_n\gets t,\quad
 x_{i+1}\gets x_i A(c_i,x_i,y_i),\quad y_i\gets y_{i+1}/B(c_i,x_i,y_i).
\]
The endpoint rows preserve the box since $\eta^{-2}q^n=o(1)$. The interior rows do so since $\lambda<q$.
Their weighted derivative norms are at most $\lambda/q+Ca_0(1+E_n)/q$ by the product rule.
The first row costs at most $\eta^{-2}q^n$.
Choose $a_0$ small and then $A_0$ large enough that $E_n=o(\eta^8)$.
The update contracts uniformly. The fixed array has bounded weighted derivative in $t$ by the geometric series for the inverse linearized equation.
This proves \eqref{wait-arc} since $x_n$ and its derivative are $O(q^n)$.
Distinct terminal values give distinct initial points by determinism. Thus each closed terminal subinterval pulls back to a compact subarc.

\subsection{Crossing the future surface}
Choose a fixed even $L$ so that the connections of Lemma~\ref{rotation-gain} lie at $|y|<a_0/4$ at index $-L$ and $|x|<a_0/4$ at $L$.
This follows first for the compact frozen family by exponential convergence and then for small scales by continuity.
Require the predicted landing phase of $f^n(c(0))$ to lie in a fixed closed interval inside $I$.
Transport this base $L$ hits forward to define the incoming axial phase $u$ and reciprocal speed $\varepsilon$ at index zero.
Then $u\in I$ and $\varepsilon/\eta\to1$ by \eqref{axial-step}.

First use the exact line $(f^n(c(0)),0,t)$ in \eqref{wait-arc}.
Its central angle determines $s$ with $|ds/dt|$ bounded above and away from zero near the connection.
At zero scale the fixed continuation is invertible on the polygon tangent and $|\theta_s|=1/\cosh s$. Compactness preserves the bounds.
At the central hit use angle, slow time, scaled angular momentum $p_t=\pi\cdot Q_\theta$ and scaled collision energy $l_{\rm hit}$.
The future family is a graph $p_t=P_f(\theta,u_{\rm hit},l_{\rm hit})$ with bounded first derivatives.
Indeed, at zero scale the angle varies regularly along the fiber, the hit phase equals the base phase, and the hit energy equals the base energy.
The inverse function theorem in slow coordinates gives uniform bounds without division by a fast time window.

Solve the first two equations of Lemma~\ref{rotation-gain} for $(\tau,d)$ along the incoming line.
Their limiting Jacobian in these variables is the identity. The second equation matches hit energies since $\partial_\tau\theta=0$ and $\partial_\tau z_0=1$.
Thus the time term drops out of the remaining equation:
\[
 \theta_s(p_t-P_f)=\varepsilon\big(H(s,u)+o_{C^1}(1)\big).
\]
This derivative includes the variation of the future label because the limiting $H$ is independent of $(\tau,d)$.
At the zero, $|H_s|$ is bounded below, so $|d(p_t-P_f)/dt|\ge c_*\eta$ for some $c_*>0$.
Transport $p_t-P_f$ to the exit by the inverse $L$ hits. It vanishes on the entire local face $y_{\rm new}=0$.
Its differential there is a bounded multiple of $dy_{\rm new}$ by the fixed continuation bounds.
Consequently $|dy_{\rm new}/dt|\ge c_1\eta$ at the crossing for some $c_1>0$.

\paragraph{Restore the arc.}
In band coordinates, the second derivatives of the fixed excursion are uniformly bounded.
On an interval of radius $c_2\eta$ about the ideal root, the derivative retains its sign and at least half its lower bound for small fixed $c_2$.
Replacing the line by \eqref{wait-arc} changes the image by $o_{C^1}(\eta^8)$.
The new root lies within $o(\eta^7)$ of the old one and the range contains $[-c_3\eta^2,c_3\eta^2]$ for some $c_3>0$.
At the root the phase error is $o(\eta^7)$ and the speed error is $o(\eta^6)$ since conversion from band radius costs $O(\eta^{-1})$.

The axial wait changes speed by $O_D(\eta)$ by \eqref{axial-step}.
Thus Lemma~\ref{rotation-gain} gives fixed constants $0<g_0<G_0$ with $g_0\le R_{\rm new}-R\le G_0$.
The new base phase differs from the predicted landing by $O(\eta)$.
Set $\eta'=1/R_{\rm new}$. Since $\eta'/\eta\to1$, retain the closed subarc $|y_{\rm new}|\le(\eta')^5$.
Its slopes are $O(\eta^{-1})$ by division by the crossing derivative, also after rescaling the base radius.
This restores \eqref{restart-arc}, including the stable coordinate bound by the strict exit margin.
Throughout this step all speeds are comparable to $R$ and flight durations to $1/R$ by the band estimates and compact transverse continuation.

\subsection{One orbit through all periods}
Let $P$ be a period in the $u$ clock. Choose $[a_1,a_2]$ strictly inside $I$ with length less than $P/2$.
Use its translates as landing intervals. Fix $D>4(P+1)$ before choosing the arc constants.
Start with a straight arc at phase $a_1$ and arbitrarily large axial speed parameter.

At the start of a cycle let the parameter be $S$ and the base phase be within $O(1/S)$ of the translated left endpoint.
Make $N=\lfloor\delta S/\log S\rfloor$ steps with waits $\lceil A_0\log R\rceil$, where $R$ is the current parameter.
The upper gain bound keeps $S\le R\le S+G_0N\le2S$.
By \eqref{axial-step} the predicted phase advance per wait lies between positive constant multiples of $(\log S)/S$.
The restart error is only $O(1/S)$. Thus the first landing clears the left endpoint and all subsequent advances are positive.
Choose $\delta>0$ small enough that the total advance is less than half the interval length.
These bounds apply inductively up to each next landing, so every step is admissible.

Now wait until the predicted phase first reaches the next translated left endpoint.
The remaining phase distance lies between $P/2$ and $2P$ for large $S$.
Each axial hit advances the phase by between $1/R$ and $3/R$, so this wait lies in the permitted range.
The overshoot and restart error are $O(1/R)$, restoring the starting condition.
Each cycle takes laboratory time bounded above and below by positive constants, by the flight duration bounds and the long wait.

Write $S_j$ for successive starting parameters. The lower gain bound gives
\[
 S_{j+1}\ge S_j(1+c/\log S_j)
\]
for some $c>0$. Hence $(\log S_j)^2$ increases by at least a fixed positive amount per cycle.
Each retained arc pulls back to a nonempty compact subarc of its predecessor.
Their nested pullbacks to the initial arc have a common point. Its orbit follows every step, with transverse hits and no finite accumulation.
During cycle $j$ its laboratory speed is at least a fixed multiple of $S_j$.
Since elapsed time is $O(j+1)$, this gives $|v(t)|\ge\exp(C\sqrt t)$ for all sufficiently large $t$ and some $C>0$.
This proves the stronger bound in Theorem~\ref{turn}.

\section{Long waits near the major axis}
When the angular velocity vanishes at the turning point, Lemma~\ref{turn-gain} gives a gain in energy rather than speed.
We must return to a phase interval of width $O(1/R)$. We use the dependence of flight time on energy to arrange this return.

\subsection{An action coordinate for both tips}
Fix $L=1/(2\varepsilon^2)$. We work on bounded intervals of $E-L$ on the axial surface.
Write $p$ for the momentum conjugate to the wall angle $\theta$ there.
The angle differs from the tip angle by $O(r)$ and $rp$ vanishes at $r=0$.
Smooth division therefore extends $p$ to the boundary. Put
\[
 K(u,r)=\int_0^r p(u,s)\theta_r(u,s)\,ds,\qquad
 I=E-p\theta_u+K_u.
\]
Then $p\,d\theta-E\,du-dK=-I\,du$.
Since $\theta_u=O(r)$, we have $I=E+O(r)$ and $I_r=-r^{-3}+O(1)$.
Thus $w=I-L$ is a coordinate. The two-hit return preserves $-w\,du$ up to an exact differential by the flight action formula.
Indeed, replacing $I$ by $w$ adds $L(du_1-du)=d\big(L(u_1-u)\big)$ to the primitive difference.
The lifted phase increment $u_1-u$ is periodic, so this differential is exact on the cylinder.

Solving for the radius gives $r=\varepsilon-\varepsilon^3w+O(\varepsilon^4)$.
After multiplying the defining equation by $\varepsilon^2$, its derivative in $r/\varepsilon$ at the limiting root is $-1$.
By \eqref{axial-step}, the return takes the form
\[
 u_1=u+c\varepsilon+\varepsilon^3(f_3(u)-cw)+O(\varepsilon^4),\qquad
 w_1=w+O(\varepsilon),\qquad c=4.
\]
The first hit changes $r$ by $O(r^4)$, too little to affect the cubic coefficient of the second flight.
The energy increment extends smoothly to any required finite order since $r_1-r$ is divisible by $r^4$.
Here and below choose the original chart regularity sufficiently high for the finite expansion and two further derivatives.

For a fixed center and fixed axes with constant eccentricity, the transformed potential is radial and the axial sections are invariant.
In that case we can instead use one hit followed by central reflection, with $c=2$.
Reflection adds $\pi$ to $\theta$ and preserves the primitive. This choice gives identical coordinates at the two tips.

\subsection{Eliminating the phase dependence to finite order}
Fix an integer $N\ge4$. We construct coordinates $(v,J)$ in which the two-hit map is
\begin{equation}\label{axial-twist}
 (v,J)\longmapsto(v+\Omega_\varepsilon(J),J)+O_{C^1}(\varepsilon^{N+1}),\qquad
 \Omega_\varepsilon'(J)=-4\varepsilon^3+O(\varepsilon^4),
\end{equation}
with $\Omega_\varepsilon(0)=4\varepsilon+O(\varepsilon^3)$.
For $c=2$ we normalize the single hit first and square it only at the end.

Write $b_1$ for the first vertical coefficient. The determinant equation at degree one gives $\partial_w b_1=0$.
Integrating the primitive difference around a horizontal circle gives $\int b_1\,du=0$.
Choose the periodic zero-mean solution of $cB_0'=b_1$.
The shear $w=J+B_0(u)$ is exact since $B_0$ has mean zero.
Subtracting $B_0(u_1)-B_0(u)$ removes the first vertical coefficient.
The same argument at degree two gives a shear $\varepsilon B_1(u)$.
Both preserve the cubic coefficient $-c$ of the action in the angle increment.
Start on a fixed interval wide enough for the bounded first shear. All later changes tend to zero.

Suppose the lower orders through degree $j-1$, $3\le j\le N$, are angle translations depending only on $J$.
Write $(a_j,b_j)$ for the degree $j$ term in the current coordinates $(u,J)$.
The determinant and the horizontal primitive integral give
\[
 \partial_u a_j+\partial_J b_j=0,\qquad \int b_j\,du=0.
\]
Indeed, the lower translation has action derivative $O(\varepsilon^3)$ and $J\int\partial_u a_j\,du=0$.
Integrate $-b_j$ in $u$ and choose the integration function of $J$ to match $a_j$ at $u=0$.
This gives a periodic $H$ with $(H_J,-H_u)=(a_j,b_j)$.
Let brackets denote phase average. Choose periodic $G$ with $cG_u=H-\langle H\rangle$.
Express old coordinates as the time $\varepsilon^{j-1}$ flow of $X=(G_J,-G_u)$ applied to new coordinates.
This flow is exact since the Lie derivative of $-J\,du$ is $d(G-JG_J)$.
The conjugation subtracts $c\partial_u X$ at degree $j$: the inverse displacement evaluates $X$ at a phase advanced by $c\varepsilon$.
Quadratic flow terms start at degree $2j-2>j$.
Only $(\langle a_j\rangle,0)$ remains. This proves \eqref{axial-twist} by finite induction.

The resulting coordinates satisfy
\begin{equation}\label{axial-label}
 v=u+O(\varepsilon^2),\qquad E=L+J+B_0(u)+O(\varepsilon)
\end{equation}
with one derivative, expressing energy at fixed $u$.
For $c=4$ the two tips have the same $B_0$.
Indeed write the single-hit energy changes as $r b_\pm(u)+O(r^2)$.
Either order gives first coefficient $b_++b_-$, since $I-E=O(r)$ changes by $O(r^2)$ on return to the same tip.
Thus an extra odd hit changes both $J$ and $v$ by $O(\varepsilon)$.
For $c=2$ the action error is already $O(\varepsilon^{N+1})$ on each hit.
Finally, on bounded action intervals $r/\varepsilon=1+O(\varepsilon^2)$.
Converting band coordinates to $(v,J)$ costs at most $O(\varepsilon^{-2})$ in first derivative, from differentiating $E=1/(2r^2)$.

\subsection{Joining all excursions at once}\label{join-all}
We give the argument for energy gains of size $d\varepsilon^m$, where $d>0$ and $m\ge0$ is an integer.
For the turning point we take $m=0$. For $m>0$ we require the single-hit action estimate from the centrally symmetric case above.
Choose $N>2m+10$ in \eqref{axial-twist}. Set
\[
 R_i=\sqrt{2L_i},\qquad \varepsilon_i=1/R_i,\qquad L_{i+1}=L_i+d\varepsilon_i^m.
\]
The outgoing end of piece $i$ and the incoming end of piece $i+1$ use the same band, centered at $L_{i+1}$.

\paragraph{Data for one excursion.}
We require two continuous families of half excursions of fixed length meeting at the same central position and time.
Their remaining matching equation in a closed square $\|h_i\|_\infty\le r_0$ must have the form
\begin{equation}\label{join-square}
 h_i+F_i=0,\qquad \|F_i\|_\infty\le C(|w_i^-|+|w_i^+|)+o(1).
\end{equation}
At the left and right ends prescribe respectively
\[
 (J,x)=(\varepsilon_i^m w_i^-,\xi_i),\qquad
 (J,y)=(\varepsilon_{i+1}^m w_i^+,\upsilon_i),\qquad
 |\xi_i|,|\upsilon_i|\le\varepsilon_i^{m+10}.
\]
The other normal coordinates must lie within a fixed radius $b_0$ inside the product chart.
Require opposite tips in the same order for every piece, $v=u_*+O(\varepsilon_i)$ at both ends, and compact transverse frozen limits with positive flight lengths.
All estimates hold uniformly for small bounded labels.

For $m=0$ these data follow from Lemma~\ref{turn-gain}.
Take $h_i$ to be the gradient of $P_2+d\tau$ on a local inverse chart about its simple zero.
Choose a fixed even number of flights on each side so the frozen tails lie strictly inside the normal bounds.
The factor $(-1)^n$ in \eqref{focal} and the opposite limits of $X_n$ give opposite tips.
First set $\xi_i=\upsilon_i=0$. Transport the axial labels to index zero by these even iterates.
By \eqref{axial-twist} the action changes by $O(\varepsilon_i^{N+1})$ with one slow derivative.
At the projected times $u_*+O(\varepsilon_i)$, \eqref{axial-label} gives the two axial energies
\[
 L_i+w_i^-+B_0(u_*)+O(\varepsilon_i),\qquad
 L_i+d+w_i^++B_0(u_*)+O(\varepsilon_i).
\]
The errors retain their order under one fast time derivative. Multiply both labels by $\varepsilon_i^2$.
The common correction cancels in \eqref{local-split}, so the perturbation of the gradient is $(0,w_i^+-w_i^-)+o(1)$.

For nonzero normal inputs solve for the free endpoint phase and normal coordinate at the prescribed central angle and slow time.
At fixed action the band radius has phase derivative $O(\varepsilon_i^2)$ by \eqref{axial-label}.
Thus the limiting projection is triangular: the phase stays fixed and the fiber projects regularly to the central angle.
The inverse function theorem gives bounded derivatives in slow coordinates on both halves.
The inputs therefore change the scaled central covectors by $O(\varepsilon_i^{10})$, still negligible after division by $\varepsilon_i^2$.
This proves \eqref{join-square} and preserves all strict margins.

\paragraph{The wait length.}
For a chain of $k$ pieces take $w_1^-=w_k^+=\xi_1=\upsilon_k=0$.
In each gap use $w_i^+=\lambda_i$ and $w_{i+1}^-=\lambda_i+\delta_i$, with $|\lambda_i|,|\delta_i|\le a_0$.
Choose $a_0$ small enough for all labels and $3Ca_0<r_0/2$.
Write $\varepsilon=\varepsilon_{i+1}$ in this gap.
Use $M=1+2n$ hits to exchange tips. Use the translation $\Omega_\varepsilon$ of the arrival tip for all $n$ pairs after the first hit.
Starting at $\lceil A\varepsilon^{-m-2}\rceil$, increase $n$ until
\[
 0\le n\Omega_\varepsilon(0)-BP\le5\varepsilon
\]
for an integer $B$ and the oriented phase period $P=\mathcal T$. This takes $O(1/\varepsilon)$ extra steps by \eqref{axial-twist}.
Fix these integers independently of the box variables and chain length.

On the axial orbit from the right base, write $v_1$ for the lifted phase after the first hit.
The action then equals $\varepsilon^m(\lambda_i+o(1))$ by the odd-hit estimate.
Its subsequent drift is $O(n\varepsilon^{N+1})=o(\varepsilon^m)$, so the orbit stays inside the larger action interval.
Summing \eqref{axial-twist} gives the terminal phase
\[
 v_1+n\Omega_\varepsilon(0)-4A\varepsilon\lambda_i+o(\varepsilon).
\]
Indeed $n\varepsilon^{m+3}=A\varepsilon+O(\varepsilon^{m+2})$ and the accumulated direct remainder is $o(\varepsilon)$.
Let $D$ be the maximum deviation from $\varepsilon^m\lambda_i$ at the starts of the pairs.
The first hit contributes $O(\varepsilon)$ for $m=0$ and $O(\varepsilon^{N+1})$ for $m>0$.
Including the subsequent drift gives $D=o(\varepsilon^m)$.
Replacing all actions in the translation sum by $\varepsilon^m\lambda_i$ therefore costs at most $5n\varepsilon^3D=o(\varepsilon)$.

\paragraph{A single finite product of boxes.}
Include all normal coordinates of every gap as variables, with $\lambda<q<1$ and
\[
 |x_j|\le b_0q^j,\qquad |y_j|\le b_0q^{M-j},\qquad 0\le j\le M.
\]
Compute the bases from the right base of piece $i$ by the first equation of \eqref{product} in coordinates $(u,r/\varepsilon)$.
The normal variables need not solve their equations yet.
On compatible lifts the base error relative to the axial orbit is at most
\[
 C\varepsilon^{-1} b_0^2 Mq^M\exp(C\varepsilon M).
\]
Indeed $|x_jy_j|\le b_0^2q^M$ even before imposing the recurrences.
Rescaling the radial component of $G$ costs at most $\varepsilon^{-1}$ and the base derivative is at most $1+C\varepsilon$.
Iterate this estimate up to and including a possible first exit from $1/2<r/\varepsilon<3/2$.
Since $q\exp(C\varepsilon)<\sqrt q$ for small $\varepsilon$, the error beats every power of $\varepsilon$.
The axial orbit has $r/\varepsilon=1+O(\varepsilon^2)$, so no exit occurs.
The error also fits inside the action chart: the axial actions stay a fixed distance from its boundary and conversion costs $O(\varepsilon^{-2})$.
Thus both terminal estimates hold on the entire box.

Update $x_0$ to the right $x$ of piece $i$ and $y_M$ to the left $y$ of piece $i+1$.
Use $x_{j+1}\gets x_j A_j$ and $y_j\gets y_{j+1}/B_j$, evaluating the factors of \eqref{product} at the input variables and computed bases.
These updates fit since $\lambda<q$. Set $\upsilon_i\gets y_0$ and $\xi_{i+1}\gets x_M$ from the input arrays.
Both fit since $b_0q^M$ is smaller than either prescribed power.

Set $h_i\gets-F_i$. Write $(v_{\rm end},J_{\rm end})$ for the computed terminal base and $v_L$ for the next left phase near $u_*$.
Use the updates
\[
 \delta_i\gets J_{\rm end}/\varepsilon^m-\lambda_i,\qquad
 \lambda_i\gets\lambda_i+\frac{v_{\rm end}-BP-v_L}{4A\varepsilon}.
\]
The first output is $o(1)$. The twist cancels the explicit $\lambda_i$ in the second output.
Its modulus is at most $(C_0+o(1))/(4A)$, where $C_0$ bounds $5+|v_1-v_L|/\varepsilon$ independently of $A$.
Choose $4Aa_0>C_0+1$, then choose $L_1$ sufficiently large independently of $k$.

This continuous self-map of a finite product of closed boxes has a fixed point by Brouwer's theorem.
At that point all normal recurrences hold and every central match is exact.
The two label equations give $J_{\rm end}=\varepsilon^m(\lambda_i+\delta_i)$ and $v_{\rm end}=v_L+BP$.
Thus all four coordinates agree at each join after translating the next piece by whole periods.
Take a diagonal subsequence as $k\to\infty$ on successive finite prefixes.
Each gap has fixed finite dimension. Continuity preserves every equation once the artificial last endpoint moves past it.
This gives one orbit, without a continuous choice among solutions for individual gaps.

\paragraph{Time and speed.}
The levels diverge since bounded levels have increments bounded below.
By the mean value theorem $R_{i+1}^{m+2}-R_i^{m+2}$ is bounded above and below by positive constants.
Throughout stage $i$ the band and transverse excursion bounds give speed comparable to $R_i$ and flight time comparable to $1/R_i$.
There are order $R_i^{m+2}$ flights, so stage time is comparable to $R_i^{m+1}$.
Time diverges. Since $i=O(R_i^{m+2})$ and the levels increase, the total through stage $i$ is $O(R_i^{2m+3})$.
Thus $|v(t)|\ge C t^{1/(2m+3)}$ for all large $t$.
Taking $m=0$ gives the cubic-root bound, including fixed axes. Increasing $L_1$ permits arbitrarily large initial speed.
This completes the proof of Theorem~\ref{turn}.

\section{Analytic motions with fixed center}
\subsection{Phase windows of different widths}
We first extend Section~\ref{join-all} to real $m\ge0$ and phase windows of width $O(\varepsilon^\nu)$, $0\le\nu\le1$.
The fixed center gives the symmetry $(q,q_z)\mapsto(-q,-q_z)$ even when the frame rotates.
It preserves \eqref{scaled}, commutes with reflection and exchanges the two tips.
Choose the same cutoff at both tips in the axial construction. Uniqueness of the invariant graph then gives symmetry of that graph.
Inversion adds $\pi$ to the angle and leaves its conjugate momentum unchanged.
Thus one hit followed by inversion preserves the restricted primitive up to an exact differential.
The normalization with $c=2$ applies, without requiring that the axial graph consist of exact tip collisions.

\begin{lemma}[Joining excursions in phase windows]\label{window-lemma}
In the symmetric axial construction fix $d>0$, real $m\ge0$, a width exponent $0\le\nu\le1$ and an integer $N>2m+10$.
Set $\varepsilon_i=(2L_i)^{-1/2}$ and $L_{i+1}=L_i+d\varepsilon_i^m$.
For every sufficiently large $L_1$ suppose each stage admits two continuous families of half excursions with fixed flight counts.
They meet at the same central position and time. Their frozen limits lie in a compact set of transverse flights of positive length.
Their outer ends lie at opposite tips in the same order at every stage.
For independent labels $|w_i^\pm|\le 2a_0$ and normal inputs $|\xi_i|,|\upsilon_i|\le\varepsilon_i^Q$, prescribe
\[
 (J,x)_{\rm left}=(\varepsilon_i^m w_i^-,\xi_i),\qquad
 (J,y)_{\rm right}=(\varepsilon_{i+1}^m w_i^+,\upsilon_i).
\]
Fix $Q\ge m+10$ and $a_0>0$ with $[-2a_0,2a_0]$ inside the action interval.
The remaining normal coordinates lie within a fixed radius $b_0$ inside the product chart.
All bounds are uniform in the parameters, the stage and the starting level.
Require both endpoint phases to lie within $O(\varepsilon_i^\nu)$ of a prescribed lift $p_i$.
Let the central variables range over a fixed closed rectangle.
Suppose two continuous normalized mismatches vanish together exactly when the half excursions match.
Each mismatch has opposite strict signs on its two corresponding faces, uniformly in the stage, labels and normal inputs.
Then for sufficiently large $L_1$ one regular future orbit follows all the pieces and satisfies \eqref{window-growth} below.
\end{lemma}

\begin{proof}
Orient each mismatch to be positive on its upper face.
Subtract it from the corresponding coordinate and project onto that coordinate interval.
A fixed point cannot lie on either face and must solve both equations.
This replaces the central update in the same Brouwer argument. Only uniform value estimates are needed.

Use a fixed lift throughout the rectangle, including when $\nu=0$.
In the gap with $\varepsilon=\varepsilon_{i+1}$ start rounding at $\lceil A\varepsilon^{\nu-m-3}\rceil$ and require
\[
 0\le n\Omega_\varepsilon(0)-BP-(p_{i+1}-p_i)\le5\varepsilon.
\]
The extra cost is still $O(\varepsilon^{-1})$ pairs. The first odd hit changes phase by $O(\varepsilon)$.
With $N>2m+10$, the accumulated action error divided by $\varepsilon^m$ is $O(\varepsilon^{N+\nu-2m-2})$.
The direct phase remainder divided by $\varepsilon^\nu$ is $O(\varepsilon^{N-m-2})$.
Both vanish. The scaled cost of replacing the actions is at most $5n\varepsilon^{3-\nu}D$, where $D$ bounds the action error as in Section~\ref{join-all}.
Since $D=o(\varepsilon^m)$ and $n\varepsilon^{m+3-\nu}=A+o(1)$, the twist contributes $-4A\lambda_i+o(1)$ to the scaled phase difference.
The other terms are bounded independently of $A$ apart from vanishing errors, since $\varepsilon_i/\varepsilon\to1$.
Use $4A\varepsilon^\nu$ in the denominator of the phase update and choose $A$ after the label radius.
The normal estimates remain valid because exponential decay in $M$ absorbs every fixed power loss.
Stage duration is now comparable to $R_i^{m+2-\nu}$. The same sum gives
\begin{equation}\label{window-growth}
 |v(t)|\ge C t^{1/(2m+4-\nu)}\qquad\text{for all sufficiently large }t.
\end{equation}
\end{proof}

\subsection{Which maxima require higher orders?}
If $e$ is nonconstant, choose a maximum and set its phase to zero.
Analyticity gives a finite odd order $n$ for the zero of $e'$, with $e'>0$ immediately to the left.
Order one is the turning point case already proved.
For $n\ge3$ put $l=\operatorname{ord}_0\omega$, with infinite order for the identically zero function.
If $l<n$, then $e'/\omega$ extends analytically with value zero.
The equation $H/\omega=0$ from Lemma~\ref{rotation-gain} therefore extends to the maximum.
There it has the simple root $s=0$ since $\mathcal A''(0)\ne0$.
Continue this root to a compact interval on the left where $\omega\ne0$ and $e'>0$.
On that interval $H_s$ stays bounded away from zero after shrinking the interval.
The incoming phase and energy equations have the same invertible limiting block as before.
Thus the rotating construction applies on that interval without any division by a vanishing angular velocity.

\subsection{Two exact balances for a fixed center}
The remaining cases can require more than two orders in the scale.
Instead of expanding the entire trajectory, we compute the changes of two functions along each flight and at each reflection.
Set $\varpi=\varepsilon\omega$, $\mu=\varepsilon^2\kappa$ and use subscripts $z$ for fast derivatives.
Write
\[
 \begin{aligned}
 L_q&=\det(q,\pi),& K&=\tfrac12(|\pi|^2+\mu|q|^2),\\
 H&=K-\varpi L_q,& \mathcal I&=L_q^2-e^2(\pi_2^2+\mu q_2^2).
 \end{aligned}
\]
Here $e$ is instantaneous. The equations $q_z=\pi-\varpi Jq$ and $\pi_z=-\mu q-\varpi J\pi$ give $(L_q)_z=0$ and
\begin{align}
 H_z&=\tfrac12\mu_z|q|^2-\varpi_z L_q,\label{flight-energy}\\
 \mathcal I_z&=-2ee_z(\pi_2^2+\mu q_2^2)-e^2\mu_z q_2^2
 +2e^2\varpi(\pi_1\pi_2+\mu q_1q_2).\label{flight-integral}
\end{align}
At the wall put $P=\pi\cdot Q_\theta$. Expanding the squares gives
\[
 L_q^2-e^2\pi_2^2=P^2-e^2\sin^2\theta\,|\pi|^2,\qquad
 \mathcal I=P^2-2e^2\sin^2\theta\,K+e^4\mu\sin^2\theta\cos^2\theta.
\]
For the second identity use $|q|^2-b^2=e^2\cos^2\theta$.
Write $[\cdot]$ for outgoing minus incoming values at one hit.
Reflection preserves $P$ and $H-e_z\pi\cdot Q_e$, so
\begin{equation}\label{jump-integral}
 [H]=e_z[\pi]\cdot Q_e,\qquad
 [\mathcal I]=-2e^2\sin^2\theta\,([H]+\varpi[L_q]).
\end{equation}
At the central vertex first reflect the incoming half by the moving wall law.
Compare $H$ and $\mathcal I$ of this reflected state with those of the outgoing half, not with the values before reflection.
Indeed, at zero scale the outgoing chord passes through a focus, so $\mathcal I=0$ and $P^2=e^2\sin^2\theta>0$.
At fixed $H$ the derivative of $\mathcal I$ with respect to $P$ is then $2P\ne0$.
The Jacobian of $(H,P)$ in $\pi$ has rows $q_z^T$ and $Q_\theta^T$, independent at this transverse frozen collision.
The inverse persists on the compact central ranges.

\paragraph{Linear terms on the focal polygon.}
Freeze the eccentricity at $\bar e$ and in this calculation write $e=\bar e$.
Use polygon time $t=z-\tau$ locally, so the hits occur at $U_i$.
For a polynomial $f$ define
\[
 C[f]=\sum_i W_i f(U_i),\qquad
 \mathcal A_*[f]=\int_{\mathbb R} f(t)\det(q,q_t)\,dt.
\]
The integrals here use the straight polygon. Both expressions converge with their first $s$ derivatives by exponential decay.
We compute the forward changes of $-\mathcal I/(2\bar e)$ to first order in perturbations of $e,\varpi,\mu$ about $(\bar e,0,0)$.
All coefficients of the perturbations in \eqref{flight-integral} and \eqref{jump-integral} can then be evaluated on the frozen flights.

On edge $i$ put $T_i=\tanh(s+ih+h/2)$ and $V_i=1/\cosh(s+ih+h/2)$.
After removing the coordinate signs and parity, the flight passes through $(-e,0)$ at $2i+1$ with velocity $(-T_i,-V_i)$.
This follows from the distance $1+eX_i$ and the addition formula.
For an eccentricity perturbation $f$, the flight integral is $\int f'(t)V_i^2\,dt$.
The adjacent flights give the coefficient of $f(U_i)$ as
\[
 V_{i-1}^2-V_i^2=b^2Y_i^2\big((1-eX_i)^{-2}-(1+eX_i)^{-2}\big)=-2\partial_s W_i.
\]
At vertex $i$ the second momentum component jumps by $-(-1)^i\rho(V_{i-1}+V_i)$.
Thus $[\pi]\cdot Q_e=eY_i(V_{i-1}+V_i)/b=2W_i$ and the jump contributes $2eY_i^2W_i f'(U_i)$.
Together these give $-2\partial_s C[f]$ because $\partial_s U_i=-eY_i^2$.

For a perturbation $\varpi=f$, the flight coefficient is $-e\pi_1\pi_2=\partial_s(\sigma\rho eV_i)=\partial_s L_q$.
The jump $eY_i^2 f(U_i)[L_q]$ supplies exactly the moving endpoint term of $\partial_s\mathcal A_*[f]$.
For $\mu=f$ only the flight term remains, namely $e\int f'(t)q_2^2\,dt/2$.
Indeed with $x=t-2i-1$ we have
\[
 |q|^2=e^2+2eT_i x+x^2,\qquad q_2^2=V_i^2x^2,\qquad
 \partial_s|q|^2=e\partial_t q_2^2.
\]
Both squares agree across each vertex. Integration by parts on finite strings therefore gives the same radial term as differentiating $-\int f|q|^2/2$ in $s$.
The outer terms vanish in the limit since $q_2^2$ and $\partial_s U_i$ decay exponentially there.
This statement concerns the derivative, not convergence of the undifferentiated integral.

\paragraph{Subtracting the diameter flight.}
For a polynomial $g$ let $B_g(0)=0$ and prescribe
\[
 B_g(t+2)-B_g(t)=\int_0^2 g(t+x)(1-x)^2\,dx.
\]
There is exactly one polynomial solution. The difference of $t^{j+1}$ has leading term $2(j+1)t^j$.
Define
\[
 Z[g]=\sum_i\left(\int_{U_i}^{U_{i+1}} g(t)|q(t)|^2\,dt
 -B_g(U_{i+1})+B_g(U_i)\right).
\]
Each summand is polynomial in the endpoint times and positions, as integration in fractional flight time shows.
It vanishes for opposite tips separated by two time units.
On each tail the difference from these data, keeping the initial time fixed, decays exponentially, also after one $s$ derivative.
Thus polynomial growth of the coefficients does not prevent local uniform convergence with that derivative.
The subtraction telescopes, so its $s$ derivative contributes nothing in the limit.
For $g_\tau(t)=g(\tau+t)$ uniqueness gives
\[
 B_{g_\tau}(t)=B_g(\tau+t)-B_g(\tau).
\]
Thus an increment in absolute time equals the corresponding increment for the translated polynomial in polygon time.
Linearity on each finite degree space gives $\partial_\tau Z[g_\tau]=Z[(g')_\tau]$.

\paragraph{Accuracy on the two halves.}
Use a common fast clock with fixed origin and central hit $z=\tau+U_0$.
For fixed $\alpha\ge2$ put $\Lambda=\varepsilon^\alpha$ and $M=\lceil C_0\log(1/\varepsilon)\rceil$.
Write $O_*$ for bounds allowing a fixed power of $1+M$.
On every fixed multiple of this window about $\tau$, assume $e-\bar e,\varpi,\mu-\mu_0$ are $O_*(\Lambda)$ in $C^2$.
Here $\mu_0=O(\varepsilon^2)$ is constant in fast time. Keep the full $\mu$ in $H$ and $\mathcal I$.
Let $f,a_1,b_1$ approximate $e-\bar e,\varpi,\mu-\mu_0$, respectively, by polynomials in $z$ of fixed degree with $C^2$ errors $O_*(\Lambda\varepsilon^2)$.
In the applications these are Taylor polynomials in slow time. Their coefficients in $t=z-\tau$ are $O_*(\Lambda)$ by interpolation.
For $g_\tau(t)=g(\tau+t)$ put
\[
 \Phi=-2C[f_\tau]+\mathcal A_*[(a_1)_\tau]-\tfrac12 Z[(b_1)_\tau].
\]
In taking the partial derivatives keep the polynomials and $\bar e$ fixed.

Take the two levels $L=1/(2\varepsilon^2)$ and $L+d\varepsilon^m$, with actions $\varepsilon^m w^-$ and $\varepsilon^m w^+$ respectively.
Use bounded labels and zero extra normal inputs. Take $N$ and the available differentiability greater than $2(m+\alpha+10)$, increasing them for the polynomial degrees if needed.
For outgoing central values let $\Delta$ denote past minus future.
\begin{proposition}[Central mismatches]\label{central-mismatches}
Under the assumptions above, the following estimates hold uniformly on compact central ranges:
\begin{align}
 -\Delta\mathcal I/(2\bar e)&=\Phi_s+O_*(\Lambda\varepsilon^2),\label{mixed-I}\\
 \Delta H&=-\Phi_\tau-\varepsilon^{m+2}(d+w^+-w^-+o(1))+O_*(\Lambda\varepsilon^2).\label{mixed-H}
\end{align}
These are estimates of values only.
\end{proposition}

\begin{proof}
First consider the invariant graph near either tip. Use angle and momentum direction relative to the diameter as transverse coordinates $x$.
They are initially known to be $O(\varepsilon)$ there. In fact they are $O_*(\Lambda)$.
Extend a graph orbit by $M$ pairs on either side. Its inverse speed stays comparable to $\varepsilon$ by the inner map.
The one-hit normalization keeps its energy within $O(1)$ of the level for bounded actions.
At a hit the scaled section energy is $H-\pi\cdot Q_z$, so $|\pi|=1+O_*(\varepsilon^2)$.
At fixed starting speed and time the pair map gives
\[
 x_{j+1}=D x_j+R_j x_j+g_j,\qquad \sup_j\|R_j\|=o(1),\quad g_j=O_*(\Lambda),
\]
where $D$ is the frozen axial derivative. Indeed the unrotated radial force preserves the axis, and both impact maps are smooth there.
The mean value formula gives the derivative estimate.
In eigenvectors of $D$ sum the contracting component from the left and the expanding component from the right.
The kernels are bounded by $K\lambda^{|i-j|}$ with uniform $\lambda<1$.
In the norm $\max_j\eta^{|j|}|x_j|$, $\lambda<\eta<1$, their norms are bounded by $K\sum_{k\in\mathbb Z}(\lambda/\eta)^{|k|}$.
Absorb the $R_j$ term. The endpoint contribution is $O(\eta^M)$, which gives the assertion at the middle for large $C_0$.

Cut the halves at indices $\pm M$. The geometric estimates of the half charts put each cut within $o(\varepsilon^{m+2\alpha+4})$ of its graph orbit in scaled variables.
Indeed the changes to fast time and scaled momentum cost at most fixed powers of $\varepsilon^{-1}$, absorbed by increasing $C_0$.
The action drift is $O_*(\varepsilon^{N+1})$. Thus $\mathcal I=O_*(\Lambda^2)$ at the cuts and $H=1/2+O_*(\varepsilon^2)$ there.
Every regular flight and jump changes $H$ by $O_*(\Lambda)$ by \eqref{flight-energy} and \eqref{jump-integral}.
Hence the speed estimate persists to the center. The angle and direction at successive hits satisfy the frozen map in either direction with residual $O_*(\varepsilon^2)$ by transversality.

Here iteration of an expanding derivative would lose the estimate. Instead let $D_j$ denote the frozen derivative along the polygon in the outward direction.
\paragraph{Uniform linear estimate.}
For either half and every length $M\ge1$, we claim that all sequences of angle and direction deviations $v_j$ satisfy
\[
 \max_{0\le j\le M}|v_j|\le K\left(|v_0^{\rm angle}|+|v_M|+
 \max_{j<M}|v_{j+1}-D_jv_j|\right).
\]
Here $K$ is independent of $M$ and the polygon parameters in the fixed compact range.
If no such $K$ exists, normalize the maximum to one along a sequence for which the parenthesis tends to zero.
Bounded lengths contradict invertibility from the terminal end.
If a maximum stays near the center, a subsequence gives a nonzero bounded half solution with zero initial angle.
Two independent bounded solutions are impossible: the paired derivatives tend to a hyperbolic matrix, and their determinants telescope in billiard coordinates $(\theta,P)$ with uniformly regular coordinate changes.
Indeed a bounded solution tends to zero by translating any nonvanishing subsequence of its tail to a bounded full solution of the limiting paired recurrence.
The polygon derivative in $s$ is bounded with nonzero initial angle, excluding this case.
A maximum escaping to infinity gives the same impossible full solution after translation and pairing, unless it stays near the cut.
There the zero terminal value excludes it by invertibility. This proves the estimate.

\paragraph{Application to the actual halves.}
The actual deviations tend uniformly to zero by compact continuation on fixed strings and geometric approach to the graph on the tails.
Their central angle difference is zero and the terminal error is $O_*(\varepsilon^2)$.
Absorbing the quadratic Taylor remainder now gives $O_*(\varepsilon^2)$ throughout.
Smooth dependence of flight duration and summation from the center give this same accuracy for hit times and for states at fractional flight times.

\paragraph{Energy at unequal cut times.}
Let $G(z)$ be the scaled section energy at zero action on the graph for level $L$. Inversion identifies the two sections.
There $H-G=O_*(\Lambda^2)$ since $Q_z=e_z Q_e$ and $Q_e$ vanishes on the axis.
The jump and rotation work are also $O_*(\Lambda^2)$ since $L_q$ is small on the graph and constant in flight.
The flight lasts $h_z^*=2+O_*(\varepsilon^2)$ and its squared radius at elapsed time $x$ is $(1-x)^2+O_*(\varepsilon^2)$.
Thus, including the negligible action drift,
\[
 G(z+h_z^*)-G(z)=\tfrac12\int_0^2 b_1'(z+x)(1-x)^2\,dx+O_*(\Lambda\varepsilon^2).
\]
Consequently $R=G-B_{b_1'}/2$ has step difference $O_*(\Lambda\varepsilon^2)$, since $B_{b_1'}'=O_*(\Lambda)$ on the window by the triangular polynomial equation in translated coordinates.
This alone does not bound the oscillation: a two-periodic function has zero difference at step two.
Choose an integer $D>\alpha+2$ at least as large as the primitive degree.
Retain $D+1$ slow derivatives in the normalization. Since $du/dz=\varepsilon$, we have $G^{(D+1)}=O(\varepsilon^{D+1})$ in fast time.
Taylor expansion at $\tau$ therefore approximates $R$ to $O_*(\Lambda\varepsilon^2)$ by a polynomial of degree at most $D$.
Evaluate its step differences at $z=\tau+j$, $0\le j<D$.
In the basis $(z-\tau)^k$, $1\le k\le D$, the matrix entries tend uniformly to $(j+2)^k-j^k$.
These column polynomials have successive degrees $0,\ldots,D-1$ and leading coefficients $2k$.
Evaluation at the $D$ distinct integers is invertible, so the perturbed inverses stay uniformly bounded.
Thus every nonconstant coefficient is $O_*(\Lambda\varepsilon^2)$, as is the oscillation of $R$.

Use this same $G$ at both cuts. To compare levels, write $L'=1/(2\eta^2)$ and keep the physical phase $u$ fixed.
By \eqref{axial-label} the section energy has the form
\[
 E=L'+J+B_0(u)+\eta F(u,J,\eta).
\]
Indeed the implicit solution for $r/\eta$ and the finite normalization are smooth at $\eta=0$ to the required order.
Smooth division of $E-L'-J-B_0(u)$ by $\eta$ therefore gives bounded $F$ with bounded first derivatives on the action interval.
For $L'=L+d\varepsilon^m$ we have $\eta=\varepsilon(1+2d\varepsilon^{m+2})^{-1/2}$.
Thus at $J=0$ the correction $\eta F$ changes by $O(\varepsilon^{m+3})$.
At either level the action changes $E$ by $J+O(\varepsilon |J|)$, even when $m=0$ and $J$ need not tend to zero.
Multiplication by the common $\varepsilon^2$ gives the level and action terms in \eqref{mixed-H}.
Both halves contribute forward changes to the central difference, counting the central jump only on the past half.
Replacing flights, limits and jumps by frozen data costs $O_*(\Lambda\varepsilon^2)$ because every term contains a field or its derivative.
Products of varying fields cost $O_*(\Lambda^2)$. The constant $\mu_0$ never occurs alone in the changes.
It multiplies $e_z$ or $\varpi$ in \eqref{flight-integral}, at cost $O_*(\Lambda\varepsilon^2)$.
The earlier linear calculation gives \eqref{mixed-I}.
For $H$ the jumps give $2C[(f')_\tau]$ and the rotation work gives $-\mathcal A_*[(a_1')_\tau]$ on the truncated string, up to exponentially small endpoint terms.
Write $z_-,z_+$ for the actual cut times. The common zero-action contribution is
\[
 G(z_-)-G(z_+)=-\tfrac12\bigl(B_{b_1'}(z_+)-B_{b_1'}(z_-)\bigr)+O_*(\Lambda\varepsilon^2).
\]
Moving each cut time to $\tau+U_{\pm M}$ costs $O_*(\Lambda\varepsilon^2)$ by the derivative bound.
The translation identity now gives precisely the subtraction in $Z[(b_1')_\tau]$.
Thus the radial work becomes $Z[(b_1')_\tau]/2$ after extending the sum.
For fixed polynomial degrees the discarded tails are bounded by $C\Lambda(1+M)^p e^{-cM}$ for some fixed $p$ and $c>0$.
Indeed the translated coefficients cost $O_*(\Lambda)$ and the focal formulas give uniform exponential decay on the compact parameter range.
Choose $cC_0>2$ in addition to the earlier cut requirements.
This proves \eqref{mixed-H}.
\end{proof}

\subsection{Odd radial moments}
For $p\ge0$ write
\[
 Z_p=Z[(\tau+t)^p],\qquad \mathcal Y_p=\int_{\mathbb R}(\tau+t)^p q_2(t)^2\,dt.
\]
Here $e$ denotes the frozen eccentricity. For odd $p>0$ we need a root of $\mathcal Y_p$ where $Z_p$ varies along the root curve.
The subtraction in $Z_p$ matters even at the highest degree in $\tau$.

\paragraph{The constant moment.}
We have $[\tau^p]Z_p=Z_0=2eb^2/3$. Indeed $B_1(t)=t/3$ for the constant test function.
On an edge of unit velocity $v$ set $G_v=(|q|^2-1)(q\cdot v)/3$. Then
\[
 G_v'=|q|^2-1/3-2\det(q,v)^2/3.
\]
At hit $i$ the two focal distances $1\pm eX_i$ give
$q_i\cdot(v^--v^+)=2b^2/(1-e^2X_i^2)$ by adding the outward unit vectors from the foci.
Thus $[G_v]=2eb^2W_i/3$. The sum of $W_i$ is one since $2W_i=T_i-T_{i-1}$.
The addition formula also gives
\[
 U_{i+1}-U_i=\frac{2b^2}{1-e^2T_i^2},\qquad
 X_{i+1}-X_i=\frac{2e(1-T_i^2)}{1-e^2T_i^2}.
\]
Since $\det(q,v)^2=e^2(1-T_i^2)$, its integral is $2eb^2$.
The outer values of $G_v$ tend to zero. Subtracting the jumps gives the stated constant.

\paragraph{Testing for a common root.}
The coefficients of both moments extend meromorphically in $s$. Use bilinear squares and integrate each edge in fractional time.
The exponential estimates on both tails hold uniformly on compact complex sets, since the real parts of $s+ih$ tend to opposite infinities as the integer $i$ varies.
Only finitely many edge polynomials can have poles on such a set.
Take positive coordinate signs and let $s\to\mathrm i\pi/2$. Put $U=U_0=-e\tanh s$ and $c=\mathrm i b/e$.
Then $U$ diverges and $bY_0/U\to c$.
Only the two incident edges have singular endpoints. Extend each line to time zero.
The incoming and outgoing lines pass through $(e,0)$ and $(-e,0)$ at times $-1$ and $1$, respectively.
Their slopes stay bounded. The primitive terms at $U$ cancel.
Thus apart from a polynomial in $\tau$ of degree at most $p$ with bounded coefficients, each moment integrates incoming minus outgoing from zero to $U$.

At $t=rU$ the two vertical coordinates are $bY_0(1\pm rU)/(1\pm U)$, with the upper sign incoming.
Subtracting the outgoing square from the incoming square gives
\[
 4(bY_0)^2\frac{(t-U)(1-tU)}{(1-U^2)^2}.
\]
After division by $U$ this tends uniformly to $4c^2r(1-r)$ for $0\le r\le1$.
The difference of the radial squares is $4b^2(t-U)/(1-U^2)$ by the vertex dot product above and equality of the squared speeds.
Set $\tau=U\lambda$. Coefficientwise in $\lambda$ we obtain
\begin{align*}
 U^{-p-2}\mathcal Y_p&\longrightarrow 4c^2 I(\lambda), & I(\lambda)&=\int_0^1 r(1-r)(\lambda+r)^p\,dr,\\
 U^{-p} Z_p&\longrightarrow 4b^2 J(\lambda)+(Z_0-2b^2)\lambda^p, & J(\lambda)&=\int_0^1(1-r)(\lambda+r)^p\,dr.
\end{align*}
Only the top coefficient of the bounded remainder survives in the second limit. The incident integral contributes $2b^2$ to that coefficient before the correction.

Integration of the derivative of $(1-r)^2(\lambda+r)^{p+1}$ gives
\[
 (p+1-2\lambda)J-(p+3)I=-\lambda^{p+1}.
\]
At a zero of $I$ we have $\lambda\ne0$ since $I(0)>0$.
A common zero requires $J=(3-e)\lambda^p/6$, hence $\lambda=-(3-e)(p+1)/(2e)<-1$.
But $I$ is strictly negative there for odd $p$.

For two degree $p$ polynomials $A,B$ the map $(f,g)\mapsto fA+gB$ from degrees below $p$ to degrees below $2p$ is square.
A common root forces singularity by evaluation. Coprimality gives injectivity since $A$ divides $g$ in the kernel.
Both limits have degree $p$, so the determinant stays nonzero near the pole after scaling, hence also before scaling.
By meromorphic continuation the original determinant cannot vanish on a real interval.

For real $s$, $\mathcal Y_p$ has positive leading coefficient and strictly positive $\tau$ derivative by integration.
Its unique real root $\tau_0(s)$ is analytic. Thus $Z_p(s,\tau_0(s))$ is not identically zero.
Both moments change sign under $(s,\tau)\mapsto(-s,-\tau)$ by reversing the vertex indices.
For the subtraction, symmetry of the diameter weight gives
\[
 B_{(-1)^p g(-\cdot)}(x)=(-1)^{p+1}B_g(-x).
\]
Uniqueness makes $\tau_0$ odd. Thus for any real $K\ne0$, the function $s\mapsto KZ_p(s,\tau_0(s))/2$ is odd and not identically zero.
It is positive on some interval. Its derivative cannot vanish throughout that interval by analyticity, so choose a regular point there with value $d$.
On a short interval about that point the gain crosses $d$. The crossing persists on a thin strip about the curve.
On the other two faces $K\mathcal Y_p$ has opposite signs.

\paragraph{Application.}
Suppose $\kappa'(u)=K u^p+O(u^{p+1})$ at the chosen phase, with $p$ odd and $K\ne0$.
Assume either constant eccentricity and zero rotation, or $l\ge n$ and $p<n-2$ at the eccentricity maximum.
Take $u=\varepsilon z$, $\bar e=e(0)$ and $\mu_0=\varepsilon^2\kappa(0)$.
At scale $\Lambda=\varepsilon^{p+3}$ only $b_1/\Lambda$ has a nonzero limiting polynomial, $K z^{p+1}/(p+1)$.
Indeed the shape and rotation fields in the second case start at order at least $n+1$ in $\varepsilon$.
By \eqref{mixed-I} and \eqref{mixed-H}, for $m=p+1$ the two scaled differences are
\[
 e K\mathcal Y_p/2+o(1),\qquad KZ_p/2-d-w^++w^-+o(1).
\]
The strip just constructed supplies the signs for sufficiently small labels. The phase width exponent is one.

\subsection{Flat maxima on the scale of one flight}
Return to $n\ge3$, $l\ge n$. Put $k=\operatorname{ord}_0\kappa'$, with the same infinite order convention as for $l$.
Suppose $k\ge n-2$. Write $A=[u^n]e'(u)\ne0$, $\beta=[u^n]\omega(u)$ and $\gamma=[u^{n-2}]\kappa'(u)$.
Set $C_j=C[(\tau+t)^j]$ and $\mathcal A_j=\mathcal A_*[(\tau+t)^j]$.
With $u=\varepsilon z$ and the same constant backgrounds, Taylor expansion gives
\[
 \varepsilon^{-n-1}\Phi\longrightarrow F=-\frac{2A}{n+1}C_{n+1}
 +\beta\mathcal A_n-\frac{\gamma}{2(n-1)}Z_{n-1}.
\]
This limit holds with first derivatives by polynomial dependence on the Taylor coefficients.
Take $m=n-1$. After division by $\varepsilon^{n+1}$, the two differences in \eqref{mixed-I} and \eqref{mixed-H} become
\[
 Q+o(1),\qquad P-d-w^++w^-+o(1),\qquad Q=F_s,\quad P=-F_\tau.
\]
Since $\sum W_i=1$, the leading coefficient of $F$ in $\tau$ is $-2A/(n+1)$.
Thus $Q$ has degree at most $n$. We show that it attains this degree and that no root branch carries constant $P$.

\paragraph{The two incident edges.}
Use the same pole and scaling $\tau=U\lambda$ as for the radial moments.
The incoming and outgoing angular momenta $\sigma\rho e\operatorname{sech}(s\mp h/2)$ tend to $\pm\mathrm i\sigma\rho b$ respectively.
Their durations divided by $U$ tend to $1$ and $-1$.
Thus each edge contributes $\mathrm i\sigma\rho b\int_0^1(\lambda+r)^n\,dr$ to the limit of $\mathcal A_n/U^{n+1}$.
The remaining edges contribute $O(1/U)$ by exponential decay.
Also $W_0\to1/e$, while the other weights sum to $1-1/e$ in the limit.
The radial estimate gives $Z_{n-1}=O(U^{n-1})$, since its derivation before the common root test uses no parity assumption.
It follows coefficientwise that
\begin{align*}
 U^{-n-1}F(s,U\lambda)&\longrightarrow G(\lambda)=c_+(\lambda+1)^{n+1}+c_-\lambda^{n+1},\\
 (n+1)c_+&=-2A/e+2\mathrm i\sigma\rho b\beta,\\
 (n+1)c_-&=-2A(1-1/e)-2\mathrm i\sigma\rho b\beta.
\end{align*}
Write $D(s,\lambda)=U^{-n-1}F(s,U\lambda)$. Its coefficients have removable singularities, so their derivatives stay bounded.
At fixed $\tau$ we have $\lambda_s=-\lambda U'/U$. Thus
\[
 \frac{Q(s,U\lambda)}{U^n U'}=(n+1)D-\lambda D_\lambda+\frac{U}{U'}D_s.
\]
Since $U/U'\to0$, we obtain for each constant $d$,
\[
 \frac{Q(s,U\lambda)}{U^n U'}\to(n+1)G-\lambda G'=(n+1)c_+(\lambda+1)^n,
 \qquad \frac{P(s,U\lambda)-d}{U^n}\to-G'.
\]
Both limiting degrees are $n$ because $c_+$ and $c_++c_-$ are nonzero.
At $-1$ the second polynomial does not vanish because $0<e<1$ gives $\Re c_-\ne0$.
Thus the degree $n$ coefficient of $Q$ cannot vanish identically on the real axis.
The determinant argument for the radial moments excludes a common root throughout any real interval for each fixed $d$.

\paragraph{A crossing without a simple root.}
On an interval of degree $n$ choose a point where $Q$ has the largest number of distinct complex roots.
Enclose the roots in disjoint disks invariant as a family under conjugation.
Each disk retains its total multiplicity nearby. Indeed, divide by the leading coefficient to make the polynomial monic.
Its roots stay bounded because the leading term dominates uniformly outside a large circle.
If the count changed along a sequence approaching the chosen point, take a subsequence on which all $n$ roots converge, counting repetitions.
Passing to the limit in the linear factors recovers exactly the original roots with their multiplicities, a contradiction.
Maximality now prevents any root from splitting.
For multiplicity $j$, the derivative $\partial_\tau^{j-1}Q$ has a simple root there, so the branch is analytic.
Conjugation preserves each real branch. Since $n$ is odd, some real branch $\tau_0(s)$ has odd multiplicity.

The determinant test shows that $P(s,\tau_0(s))$ is nonconstant. Choose a point where its value and derivative are nonzero.
If the value is negative, replace $(s,\tau,\sigma,\rho)$ by $(-s,-\tau,-\sigma,\rho)$.
Reindexing $i\mapsto-i$ reverses the polygon and negates its times.
The even vertex and radial moments remain unchanged. Reversal negates the signed area, which compensates the odd power in $\mathcal A_n$.
Thus $F$ stays unchanged and $P$ changes sign.

Take $d$ equal to the resulting positive value. Along the branch $P-d$ has opposite signs at the ends of a short interval.
These signs persist across a thin strip in $\tau-\tau_0(s)$.
Polynomial division factors $Q$ there into $(\tau-\tau_0(s))^j$ times a continuous nonzero function.
Thus $Q$ has opposite signs on the other faces, even for $j>1$.
Small labels and the uniform errors preserve all four signs. The phase width exponent is one.

\subsection{Moving the reference phase}
It remains to treat even $k<n-2$ when $l\ge n$. The transverse moment $\mathcal Y_k$ is now strictly positive.
We move away from the maximum until the linear effects of shape and dilation cancel.

\paragraph{Why one shift cancels both effects.}
Put $S=\sum_iY_i^2$ and $M_1(s)=\sum_iW_iU_i$, so $C_1=\tau+M_1$.
We claim
\[
 M_1'=-S,\qquad Z_1=Z_0 C_1.
\]
Indeed, differentiate $2W_i=T_i-T_{i-1}$ and sum by parts. With $\ell_i=U_{i+1}-U_i$ this gives
\[
 M_1'=-\tfrac12\sum_i\ell_i V_i^2-e\sum_iW_iY_i^2.
\]
The first sum including the factor $1/2$ is $b^2/e$ by the angular momentum integral.
Summing $W_i(b^2+e^2Y_i^2)=eY_i^2$ proves the first claim.
Integrating $q_2^2$ between each vertex and its two neighboring foci gives
\[
 \mathcal Y_0=\sum_i b^2Y_i^2\big((1-eX_i)+(1+eX_i)\big)/3=2b^2S/3.
\]
The linear radial calculation gives $\partial_s Z_1=-e\mathcal Y_0=-Z_0 S$.
The two sides of the second claim also have equal $\tau$ derivatives and vanish together at $s=\tau=0$ by reversal.

\paragraph{The shifted root.}
Write $c=[u^k]\kappa'(u)$ and set
\[
 D=n-k,\quad r=\varepsilon^{1/D},\quad H_*=r^2,\quad
 \delta=r^{D-2}=\varepsilon/H_*,\quad \Lambda=\varepsilon H_*^n.
\]
Freeze the polygon at the reference phase $u$, with fast clock $z$ measuring displacement from $u$ in units of $\varepsilon$.
Take $\mu_0=\varepsilon^2\kappa(u)$. By the first moment identities, the degree-one shape and radial terms together give $-\varepsilon R(u)C_1$, where
\[
 R(u)=2e'(u)+\tfrac12\varepsilon^2 Z_0(e(u))\kappa'(u).
\]
Since $\varepsilon^2=H_*^D$, the quotient $R(H_*x)/H_*^n$ extends analytically to $H_*=0$ with value
\[
 R_0(x)=2A x^n+\tfrac12 Z_0(e(0))c x^k.
\]
Since $D$ is odd, there is a unique nonzero real root $x_0$. It satisfies
\[
 x_0^D=-Z_0(e(0))c/(4A),\qquad C_*=R_0'(x_0)=2DA x_0^{n-1}\ne0.
\]
The implicit function theorem gives an analytic $x(H_*)$ through $x_0$ and an exact root $u_b=H_*x(H_*)$ of $R$.

Write $q=l-n$, allowing infinity for zero rotation. At $u=H_*x$ near this root the clock argument is $H_*(x+\delta z)$.
The fast derivatives of shape and radial fields are $\Lambda$ times analytic functions of $H_*$ and $x+\delta z$.
This follows by factoring $u^n$ from $e'$ and $u^k$ from $\kappa'$.
Hence their degree $j\ge1$ coefficients are $O(\Lambda\delta^{j-1})$.
Rotation gives $O(\Lambda H_*^q\delta^j)$ for $j\ge0$, or zero.
Choose a Taylor degree $J$ with $J(D-2)>2D$.
On the logarithmic window, the remainder and its first two fast derivatives are $O_*(\Lambda\delta^J)$.
Indeed, the derivative of order $J+1$ has this bound throughout the window, and Taylor integration costs only powers of the window length.
Since $\delta^J=o(\varepsilon^2)$, the estimates for the two halves apply.
The error $O_*(\Lambda\varepsilon^2)$ is $o(\Lambda\delta^2)$ because $\varepsilon^2/\delta^2=H_*^2$.

\paragraph{When rotation dominates the quadratic term.}
Suppose $2q<D-2$. Take $u=u_b+H_*^{1+q}y$ and $\tau=0$.
Differentiate the potential at fixed reference phase before this substitution.
Divide $(\Phi_s,-\Phi_\tau)$ by $\Lambda H_*^q$. Since $\delta/H_*^q\to0$, the limit is
\[
 \big(R_*(y)S(s)+W_*(y)\mathcal A_0'(s),\ R_*(y)\big),
\]
with the polygon now at $e(0)$. Writing $B_l=[u^l]\omega(u)$, we have
\[
 (R_*,W_*)=\begin{cases}
 (R_0(x_0+y),B_l(x_0+y)^l),&q=0,\\
 (C_*y,B_l x_0^l),&q>0.
 \end{cases}
\]
For $q>0$ this follows by expansion at the exact root, not at its limit.
In both cases $R_*(0)=0$, $R_*'(0)=C_*$ and $W_*(0)\ne0$.
The area $\mathcal A_0$ is even by reversal with reflection. It is nonconstant since $\mathcal A_0/U\to2\mathrm i\sigma\rho b$ at the pole.
Thus $-\mathcal A_0'/S$ is odd and not identically zero.
Invert $R_*/W_*$ near zero to solve the first equation for $y(s)$.
Its first nonzero Taylor term has odd degree, as does that of $R_*(y(s))$.
Choose a positive value $d$ near zero with nonzero derivative along this branch.
The first component has $y$ derivative $C_* S(0)\ne0$ at the origin, hence also near it.
Along its zero curve the second component has nonzero derivative at the chosen point.
Thus the two equations have an invertible derivative, so a small box in their limiting coordinates gives the required signs.
Use $\varepsilon^{m+2}=\Lambda H_*^q$, so $m=2(n+q)/D-1\ge1$.
The width exponent is $2(1+q)/D<1$. The endpoint phase errors of order $\varepsilon$ therefore fit inside this window about $u_b$.

\paragraph{When rotation is smaller than the quadratic term.}
Now $2q>D-2$, including zero rotation. Equality is impossible since $D$ is odd.
Set $u=u_b$, $\Gamma=\Lambda\delta$ and let $\tau$ vary. Put
\begin{align*}
 A_2&=e''(u_b)/H_*^{n-1}, & B_2&=\varepsilon^2\kappa''(u_b)/H_*^{n-1},\\
 A_3&=n(n-1)A x_0^{n-2}, & B_3&=k(k-1)c x_0^{k-2}.
\end{align*}
The first row extends analytically to $H_*=0$ with values $nA x_0^{n-1}$ and $kc x_0^{k-1}$, also for $k=0$.
Use the eccentricity $e(u_b)$ and write $v=\tau+M_1(s)$. The identities for $C_1,Z_1$ give
\[
 C_2=v^2+C_2|_{v=0},\qquad Z_2=Z_0v^2+Z_2|_{v=0}.
\]
Thus, with $C(H_*)=2A_2+Z_0B_2/2$ and $C(0)=C_*$, we obtain
\begin{align*}
 \Phi/\Gamma&=-C(H_*)v^2/2+V(H_*,s)+T(r)\mathcal A_0(s)+\delta F_3(s,\tau)+o(\delta),\\
 V&=\left.(-A_2 C_2-B_2 Z_2/4)\right|_{v=0},\qquad
 T=\omega(u_b)/(H_*^n\delta),\\
 F_3&=-A_3 C_3/3-B_3 Z_3/12.
\end{align*}
Only in $F_3$ use the limiting eccentricity $e(0)$. Indeed $\Gamma=\varepsilon^2H_*^{n-1}$ and $\Gamma\delta=\varepsilon^3H_*^{n-2}$ give the quadratic and cubic Taylor factors.
Higher degrees cost $O(\delta^2)$ after division by $\Gamma$.
Unless identically zero, $T$ starts at order $r^{2q-D+2}$ and the varying rotation terms cost $O(|T|\delta)$.
These estimates include first derivatives in $s,\tau$ on compact sets by exponential convergence.
The moments depend analytically on eccentricity there, since $\Re h$ stays positive in a small complex neighborhood.

\paragraph{Why the cubic term suffices.}
At $v=0$ expand through order $r^{D-2}$. Only $V$ contributes even powers.
The area term has odd powers with coefficients even in $s$.
At the last order the centered cubic $F_3(s,-M_1(s))$ at $e(0)$ is odd by reversal.
Replacing the current $M_1$ by its limit here costs $O(\delta H_*)=o(\delta)$, also after one $s$ derivative.
Thus rotation cannot cancel any nonzero centered cubic identically.

Suppose $V(0,s)$ is constant. Write $e=e(0)$ and $s=\mathrm i\pi/2+\zeta$.
Since $W_0\to1/e$ and $U_0\sim-e/\zeta$, we have $M_1\sim-1/\zeta$.
At $\tau=-M_1$ the coefficients of $\zeta^{-j}$ for $j=2,3$ are
\begin{align*}
 [\zeta^{-j}]C_j&=\big((1-e)^j-(1-e)\big)/e,\\
 [\zeta^{-j}]Z_j&=Z_0+4b^2\int_0^1(1-t)\big((1-et)^j-1\big)\,dt.
\end{align*}
For the first formula only vertex zero changes the limiting scaled time from $1$ to $1-e$.
For the second use $\tau/U_0\to-1/e$ in the radial limit and multiply by $(-e)^j$.
The term outside the integral contributes $Z_0-2b^2$.
Integrating $t^i(1-t)$ gives $1/((i+1)(i+2))$. Thus the two rows of coefficients are
\[
 \begin{array}{c|cc}
 j&C_j&Z_j\\ \hline
 2&-(1-e)&-Z_0(1-e/2)\\
 3&-(1-e)(2-e)&-Z_0(2-3e/2+3e^2/10).
 \end{array}
\]
The equation for $x_0^D$ gives
\[
 \frac{B_2(0)Z_0}{4A_2(0)}=-\frac{k}{n},\qquad
 \frac{B_3Z_0}{4A_3}=-\frac{k(k-1)}{n(n-1)}.
\]
For constancy the quadratic pole must cancel. Thus $1-e=(k/n)(1-e/2)$.
This excludes $k=0$. Put $f=2-3e/2+3e^2/10>0$.
The cubic coefficient divided by $A_3/3\ne0$ is
\[
 (1-e)(2-e)-\frac{k(k-1)}{n(n-1)}f>0.
\]
Indeed the fraction is at most $(k/n)^2$ and
\[
 (2-e)(1-e/2)^2-(1-e)f=e(10-6e+e^2)/20>0.
\]
The cubic therefore has a pole and cannot vanish identically on the real axis.

\paragraph{Recovering the gain.}
Let $W(s)$ be the first nonconstant coefficient at $v=0$, of order $r^j$, $0\le j\le D-2$.
It has the limiting period $h(e(0))$. Indeed shifting $s$ by the current period reindexes the vertices and subtracts two from their times.
Centering adds those two units back. The primitive differences respect this translation by uniqueness up to constants.
Apply this period identity to $V+T\mathcal A_0$. The centered cubic already has the limiting period and enters only at the last order.
All coefficients before order $j$ are constant. Subtract them from both sides, divide by $r^j$ and take the limit on compact intervals.
This gives the asserted period even when $j=D-2$.

Put $v=r^j y$ and divide $(\Phi_s,-\Phi_\tau)$ by $\Gamma r^j$. Denote the limits by $(Q,P)$.
At fixed $v$ we have $\tau_s=S$, so the derivative at fixed $v$ gives the combination $Q-SP$ in the limit.
The square is independent of $s$ at fixed $v$. Moving from zero to $r^jy$ in the cubic changes its centered derivative by $O(\delta r^j)$ before division by $r^j$.
In the gain equation the square contributes $C(H_*)y$. The cubic carries the factor $\delta/r^j=r^{D-2-j}$, which survives only at the last order.
Consequently, using limiting moments,
\[
 \begin{gathered}
 Q-SP=W'(s),\qquad P=C_*y+L(s),\\
 L(s)=\begin{cases}0&j<D-2,\\-\partial_\tau F_3(s,-M_1(s))&j=D-2.\end{cases}
 \end{gathered}
\]
On $Q=0$ the gain is $g=-W'/S$. Periodicity and $S>0$ give both signs.
Choose $d=g(s)>0$ where $g'(s)\ne0$. Since $Q_y=SC_*\ne0$, the determinant of $(Q,P-d)$ in $(s,y)$ is $-SC_*g'$ there.
Use these limiting equations as local box coordinates. The errors in \eqref{mixed-I} and \eqref{mixed-H} other than the label terms are $o(\Gamma r^j)$ since $r^j\ge\delta$.
Take $\varepsilon^{m+2}=\Gamma r^j$, equivalently $m=(2n-2+j)/D>0$, and width exponent one about $u_b$.
Small labels preserve the signs. This completes the displaced cases without differentiating the mismatch errors.

\subsection{Constant eccentricity}
Suppose first that $\omega$ does not vanish on a closed phase interval. Take the slow phase $u$ in this interval and $\tau=0$.
Here rotation has order $\varepsilon$, so the small field hypothesis of \eqref{mixed-I} does not apply.
Instead we use the absence of jumps in $H$ and the exact equation
\[
 H_z=\varepsilon^3\kappa'(u+\varepsilon z)|q|^2/2-\varepsilon^2\omega'(u+\varepsilon z)L_q.
\]
At the logarithmic cuts the transverse coordinates are $O(\varepsilon)$ by the graph estimates.
Choose the cuts so that the distance to the graph in scaled variables and the polygon tails are $O(\varepsilon^6)$.
There $H=1/2+O(\varepsilon^2)$ by normalization and $\mathcal I=O(\varepsilon^2)$ by the boundary formula.
Indeed both $P$ and $\sin\theta$ are $O(\varepsilon)$.

On $1/2\le |\pi|\le2$ integration gives $H=1/2+O_*(\varepsilon^2)$.
Completing the square gives $|\pi-\varpi Jq|^2=2H+(\varpi^2-\mu)|q|^2$, where $J$ rotates by a right angle.
Thus $|\pi|=1+O_*(\varepsilon)$, excluding a first exit even at reflection.
The angle and direction recurrence now has residual $O_*(\varepsilon)$ by smooth dependence at transverse hits.
The same linear estimate from the central angle and terminal state gives $O_*(\varepsilon)$ errors throughout both halves, including times and fractional flight states.
In \eqref{flight-integral} and \eqref{jump-integral} replace $\varpi$ by $\varepsilon\omega(u)$ and its multipliers by polygon values.
The errors cost $O_*(\varepsilon^2)$, while $\mu_z=O(\varepsilon^3)$.
The area calculation therefore gives
\[
 -\Delta\mathcal I/(2e)=\varepsilon\omega(u)\mathcal A_0'(s)+O_*(\varepsilon^2).
\]

Write the zero-action graph energy as $G(z)=1/2+\varepsilon^2 Q(u+\varepsilon z,\varepsilon)$.
Normalization bounds the first two phase derivatives of $Q$. Hence $G'=O(\varepsilon^3)$ and $G''=O(\varepsilon^4)$.
If $\omega$ varies, the cut difference at zero action and common level costs only $O_*(\varepsilon^3)$.
The leading work is then $-\varepsilon^2\omega'(u)\mathcal A_0(s)$.

If $\omega$ is constant, follow the graph for one hit of duration $h_1=2+O(\varepsilon)$ from $z=0$.
The axial integral of $(1-z)^2$ is $2/3$. The graph flight differs by $O(\varepsilon)$ and action drift costs $O(\varepsilon^{N+3})$ in scaled energy.
Consequently
\[
 G(h_1)-G(0)=\varepsilon^3\kappa'(u)/3+O(\varepsilon^4),\qquad
 G'(0)=\varepsilon^3\kappa'(u)/6+O(\varepsilon^4).
\]
The second derivative bound extends this linear approximation across the window with error $O_*(\varepsilon^4)$.
Subtracting the forward graph increment therefore replaces $|q|^2$ by $|q|^2-1/3$ in the leading radial integral.
In either case polygon replacement costs one extra power of $\varepsilon$ up to logarithms.
For the radial term the cancellation concerns whole flights, not the pointwise integrand.
On each limiting axial flight the integral is $2/3-2/3=0$.
The integral depends smoothly on the two endpoints since the chord length stays away from zero.
Thus the radial flight integrals decay exponentially on both tails, as do the signed areas.
Including the level and action offsets as in \eqref{mixed-H} gives
\[
 \varepsilon^{-m-2}\Delta H=d_*(s,u)-d-w^++w^-+o(1),
\]
where
\[
 d_*=\begin{cases}
 -\omega'(u)\mathcal A_0(s)&\omega\text{ variable},\quad m=0,\\
 \kappa'(u)Z_0/2&\omega\text{ constant},\quad m=1.
 \end{cases}
\]

For variable $\omega$, choose $\omega'<0$ and $\omega\omega''\ne0$ by periodicity and analyticity.
Choose the polygon signs so $\mathcal A_0(0)>0$.
For constant nonzero $\omega$ and varying major semiaxis $a$, the function $\kappa$ varies.
Otherwise $\ddot a=\kappa/a^3$ has constant sign or vanishes identically, contrary to nonconstant periodic motion.
Choose $\kappa'>0$ and $\kappa''\ne0$.
In both cases take $d=d_*(0,u)>0$. The first limiting equation has zero phase derivative and nonzero $s$ derivative $\omega\mathcal A_0''(0)$.
The gain has nonzero phase derivative. Thus the limiting coordinates give the signs with width exponent zero.
For identically zero $\omega$ and varying $a$, choose a maximum of $\kappa$.
Its derivative vanishes to finite odd order, so the odd radial moment argument applies.

\paragraph{From the local signs to a single trajectory.}
We collect the choices of $(m,\nu)$ for Lemma~\ref{window-lemma}.
For variable eccentricity, Theorem~\ref{turn} covers $n=1$ and the rotating construction covers $l<n$ for $n\ge3$.
For $n\ge3$ and $l\ge n$ the choices are
\[
\begin{array}{ll}
 \text{Condition}&\text{Gain and width exponents }(m,\nu)\\[3pt]
 k\ge n-2 &(n-1,1)\\
 k<n-2,\ k\text{ odd} &(k+1,1)\\
 k<n-2,\ k\text{ even},\ 2q<D-2
 &(2(n+q)/D-1,\ 2(1+q)/D)\\
 k<n-2,\ k\text{ even},\ 2q>D-2
 &((2n-2+j)/D,1).
\end{array}
\]
The second row uses $p=k$. In the last two rows $D=n-k$ is odd and at least three.
Thus equality cannot occur, and $2q<D-2$ gives $0<2(1+q)/D<1$.
For constant eccentricity, variable rotation gives $(0,0)$.
If $a$ varies and $\omega$ is constant, use $(1,0)$ for nonzero rotation and $(p+1,1)$ for zero rotation.
For these applications divide the gain equation by $\varepsilon^{m+2}$.
Use the same divisor in \eqref{mixed-I}. For constant eccentricity with nonzero rotation the first equation instead needs only division by $\varepsilon$.

In each higher order case fix the rectangle first. For an invertible limiting pair take the inverse image of a small closed square about zero.
For an odd multiple root use the strip coordinates described above. These choices keep $s$ compact.
Choose fixed outer vertices far enough along both tails to lie inside the product charts with the required margin.
Use indices $-K,K$ for one large even $K$. By \eqref{focal} their first coordinates tend to $-\sigma,\sigma$, respectively, uniformly for bounded $s$.
Thus the odd wait takes the right tip to the next left tip. Keep $K$ and the polygon signs fixed at every stage.
The first hit exchanges tips with action error $O(\varepsilon^{N+1})=o(\varepsilon^m)$ by the symmetric normalization.
The remaining pairs preserve the arrival tip.
The intervening frozen flights have positive length and transverse incidence uniformly by compactness.
The logarithmic cuts used to estimate the differences are not the ends of the pieces that we join.

At stage $i$ use $\varepsilon=\varepsilon_i$. The right action in Section~\ref{join-all} is $\varepsilon_{i+1}^m w_i^+$ rather than $\varepsilon_i^m w_i^+$.
Since $(\varepsilon_{i+1}/\varepsilon_i)^m=1+O(\varepsilon_i^{m+2})$, this changes the normalized offset by $o(1)$ uniformly for bounded labels.
In all seven cases the normalized energy equation contains $w_i^- - w_i^+$, up to this uniform error.
Its absolute contribution is at most $4a_0$ on the full box $|w_i^\pm|\le 2a_0$.
Let $\eta_{\rm face}$ be the minimum absolute value of the limiting energy mismatch at zero labels on the two energy faces.
The strict signs and compactness give $\eta_{\rm face}>0$. Choose $4a_0<\eta_{\rm face}/2$. Then take $L_1$ large enough that the remaining errors total less than $\eta_{\rm face}/2$.
We now choose the normal input exponent $Q$ in Lemma~\ref{window-lemma}.
Indeed the fixed continuations and changes of coordinates have derivatives bounded by a fixed power $O(\varepsilon_i^{-b})$ in these inputs.
This follows from smoothness in the scaled charts, with only powers lost in converting time and energy coordinates.
Take $Q>b+m+10$. Even after division by $\varepsilon_i^{m+2}$ the change tends uniformly to zero.
The normal outputs across the wait still fit these intervals by geometric decay. No perturbed input needs propagation to a logarithmic cut.

Use the reference phase as $p_i$, in particular $u_b(\varepsilon_i)$ in the displaced cases before adding the box displacement.
The fast central offset and the fixed flights change phase by $O(\varepsilon_i)$, within every stated window.
For a fixed phase interval use one fixed lift and $\nu=0$.
Thus the projected updates apply simultaneously at every stage once $L_1$ is large enough.
Lemma~\ref{window-lemma} gives one regular future trajectory with the positive power bound \eqref{window-growth}.

\paragraph{Rigid motion and singular endpoints.}
Only constant $a$ and constant $\omega$ remain. Since $e$ is constant, these conditions mean constant semiaxes and constant laboratory angular velocity $\Omega$.
Section~\ref{rigid-bound} gives the invariant and speed bound for every finite collision sequence.
It remains to show that the velocity has a limit if the collision times accumulate.

If successive hits accumulate at finite time, the speed bound makes position Lipschitz up to that time.
The outward normals $n_i$ therefore converge to a unit normal $n_*$. Put $\alpha_i=(v_i^--\Omega Jx_i)\cdot n_i\ge0$.
Eventually $n_i\cdot n_*\ge1/2$, so the jumps $-2\alpha_i n_i$ decrease $v\cdot n_*$ by at least $\alpha_i$ each.
Bounded velocity implies $\sum_i\alpha_i<\infty$ on this tail. Both velocities converge to the same limit, tangent relative to the wall.
The invariant and bound persist by continuity at the endpoint and on any continuation from that state by the same law.
We assert neither existence of such a continuation nor a common bound over initial states.
This completes the proof of Theorem~\ref{analytic}.

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research system operated by Nth Research Collective.
Beyond assisted with the literature search, the development and checking of the proofs, and the text.
The author accepts full responsibility for all mathematical claims and proofs.


\begin{thebibliography}{99}
\bibitem{Dol} D.~Dolgopyat, ``Fermi acceleration'', extended version of the lecture at the Canadian Mathematical Society Winter Meeting, December 11, 2006.
\newline\url{https://math.umd.edu/~dolgop/FA.pdf}.
\bibitem{Bat} B.~Batisti\'c, \emph{Fermi acceleration in chaotic shape-preserving billiards}, arXiv:1311.4972v2.
\bibitem{DFT} C.~P. Dettmann, V.~Fain and D.~Turaev, \emph{Splitting of separatrices, scattering maps, and energy growth for a billiard inside a time-dependent symmetric domain close to an ellipse}, Nonlinearity \textbf{31} (2018), 667--700.
\bibitem{GT} V.~Gelfreich and D.~Turaev, \emph{Fermi acceleration in non-autonomous billiards}, J. Phys. A \textbf{41} (2008), 212003.
\bibitem{G} V.~Gelfreich, V.~Rom-Kedar and D.~Turaev, \emph{Fermi acceleration and adiabatic invariants for non-autonomous billiards}, Chaos \textbf{22} (2012), 033116.
\bibitem{IN} A.~P. Itin and A.~I. Neishtadt, \emph{Resonant phenomena in slowly perturbed elliptic billiards}, Regul. Chaotic Dyn. \textbf{8} (2003), 59--66.
\bibitem{K} J.~Koiller, R.~Markarian, S.~Oliffson Kamphorst and S.~Pinto de Carvalho, \emph{Static and time-dependent perturbations of the classical elliptical billiard}, J. Stat. Phys. \textbf{83} (1996), 127--143.
\bibitem{L} F.~Lenz, F.~K. Diakonos and P.~Schmelcher, \emph{Tunable Fermi acceleration in the driven elliptical billiard}, Phys. Rev. Lett. \textbf{100} (2008), 014103.
\bibitem{LB} E.~D. Leonel and L.~A. Bunimovich, \emph{Suppressing Fermi acceleration in a driven elliptical billiard}, Phys. Rev. Lett. \textbf{104} (2010), 224101.
\end{thebibliography}
\end{document}